\documentclass[12pt]{article}
\usepackage{amsmath,amssymb,amsfonts,mathtools}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{amsthm,enumitem,needspace}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage[affil-it]{authblk}
\usepackage{microtype}
\usepackage[colorlinks=true,allcolors=blue,
  pdftitle={From condensed Ext to Ext after forcing},
  pdfauthor={Zhenyu Sun}]{hyperref}

\setlist[enumerate,1]{label=\textup{(\roman*)},beginpenalty=10000,
  leftmargin=2.35em,itemsep=2pt,parsep=0pt}
\setlist[enumerate,2]{label=\textup{(\alph*)},leftmargin=2em,itemsep=1pt,parsep=0pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}
\newcommand{\cE}{\mathcal E}
\newcommand{\cX}{\mathcal X}
\newcommand{\cA}{\mathcal A}
\newcommand{\Ab}{\mathrm{Ab}}
\newcommand{\Cond}{\mathrm{Cond}}
\newcommand{\Sh}{\mathrm{Sh}}
\newcommand{\cAb}{\mathrm{CondAb}}
\newcommand{\cc}[1]{\underline{#1}}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\coker}{coker}
\DeclareMathOperator{\Cone}{Cone}
\DeclareMathOperator{\injdim}{injdim}
\DeclareMathOperator{\Ann}{Ann}
\newcommand{\RH}{\mathbf R\!\operatorname{Hom}}
\newcommand{\RiH}{\mathbf R\!\underline{\operatorname{Hom}}}
\newcommand{\cExt}{\underline{\operatorname{Ext}}}
\newcommand{\ck}[1]{\check{#1}}
\newcommand{\bv}[1]{\left[\!\left[\,#1\,\right]\!\right]}
\newcommand{\rest}{\mathbin{\upharpoonright}}
\newcommand{\loc}{\mathrm{loc}}
\newcommand{\des}{\operatorname{Desc}}
\newcommand{\BLS}{Bergfalk, Lambie-Hanson and \v{S}aroch}
\newcommand{\otL}{\otimes^{\mathbf L}}
\newcommand{\fpart}{\mathop{\rm Part}}
\newcommand{\WD}{\mathrm{WD}}
\newcommand{\colim}{\operatorname*{colim}}
\numberwithin{equation}{section}
\title{From condensed Ext to Ext after forcing}
\author{Zhenyu Sun}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Let $B$ be a nontrivial complete Boolean algebra with Stone space $S$, and let
$A$ be an abelian group. We prove that the natural map from
$\cExt^1_{\cAb}(\cc A,\cc\Z)(S)$ to $B$-names for elements of
$\Ext^1(A,\Z)$ computed after forcing is surjective. Rounding a rational
lift bounds the value of a representative on each relation by half the
sum of the absolute values of its coefficients. This proves
Conjecture~13.1 of Bergfalk, Lambie-Hanson and \v{S}aroch.

For each class in the kernel we compute the largest Boolean element
on which the class vanishes locally. The formula uses the integer
characters of finite-rank pure subgroups of $A/A_{\mathrm{tor}}$.
For the Cohen algebra the local kernel vanishes precisely when
$A/A_{\mathrm{tor}}\simeq H\oplus G$, where $H$ has finite rank and
$\Ext^1(G,\Z^{(\mathfrak c)})=0$ for $\mathfrak c=2^{\aleph_0}$.
In $V=L$, weak distributivity at the nonfree rank decides local
vanishing for every $B$. Relative to $\mathsf{ZFC}$ it is consistent
that every atomless $B$ admits two groups of equal nonfree rank with
different answers.

Localization on the slice over $S$ extends the comparison to unbounded
derived Hom. For locally compact abelian coefficients we exhibit one
countable group that tests injectivity and surjectivity in degree one
for all discrete sources.
\end{abstract}

\tableofcontents
\clearpage

\section{Introduction}\label{sec:intro}

An integer chosen by forcing can have infinitely many possible values.
An integer varying continuously on a compact space has only finitely
many. For extensions of abelian groups these two observations lead to
a question about representatives. Can one change a representative of
a given extension class so that its value on each relation has only
finitely many possibilities?

Let $B$ be a nontrivial complete Boolean algebra, let $S=S(B)$ be its
Stone space, and fix an abelian group $A$ in the ground model $V$.
We write $\ck A$ for its canonical name and $\cc A$ for the condensed
group associated to $A$ with the discrete topology. Recall that $A$ is
Whitehead if $\Ext^1_{\Z}(A,\Z)=0$. In their study of the condensed
Whitehead problem, \BLS{} asked whether
\begin{equation}\label{eq:conjecture}
 1_B\Vdash \Ext^1_{\Z}(\ck A,\ck\Z)\ne0
 \quad\Longrightarrow\quad
 \cExt^1_{\cAb}(\cc A,\cc\Z)(S)\ne0
\end{equation}
for each fixed $B$ \cite[Conjecture~13.1]{BLS}. They proved the implication
when a witness to nonvanishing in a free resolution is bounded on a
basis of the relation group by a function in $V$
\cite[Theorem~9.2]{BLS}. There is a single such bound for all classes,
even as $B$ varies.

\begin{theorem}[Bounded representatives]\label{thm:round}
Fix a free resolution $0\to K\hookrightarrow F\to A\to0$ in $V$ and
a basis $X$ of $F$. In every forcing extension, each class in
$\Ext^1_{\Z}(A,\Z)$ has a representative $\rho:K\to\Z$ satisfying
\begin{equation}\label{eq:round}
 |\rho(t)|\le e(t):=\left\lfloor\frac12\sum_{x\in X}|m_x(t)|\right\rfloor
 \qquad\left(t=\sum_{x\in X}m_x(t)x\in K\right).
\end{equation}
In particular, \eqref{eq:conjecture} holds in $\mathsf{ZFC}$.
\end{theorem}

\begin{proof}
The resolution stays free and exact, since its elements have finite
expressions in the chosen bases. Work in the extension. Two maps
$K\to\Z$ represent the same class exactly when their difference extends
over $F$. Given one such map $\tau$, first allow rational values.
Divisibility of $\Q$ gives an extension $q:F\to\Q$ of $\tau$.
Now round on the basis of the ambient free group $F$. Define
$u:F\to\Z$ by $u(x)=\lfloor q(x)+1/2\rfloor$ for $x\in X$. Then
$\rho=\tau-u|_K$ represents the original class and
\[
 |\rho(t)|=\left|\sum_x m_x(t)\big(q(x)-u(x)\big)\right|
            \le \tfrac12\sum_x|m_x(t)|.
\]
The left side is integral. If the class is nonzero, $\rho$ does not
extend over $F$. Restricting the ground-model function $e$ to a basis
of $K$ now gives the hypothesis of \cite[Theorem~9.2]{BLS}.
\end{proof}

For $K=m\Z\subseteq F=\Z$ with $m>0$, the residue class of
$\lfloor m/2\rfloor$ requires $|\rho(m)|\ge\lfloor m/2\rfloor$.
Thus even a presentation with one relation can attain the bound.

\subsection{What is lost on passing to names?}

For a discrete module $M$ put $C_B(M)=C(S,M)$ and let $D_B(M)$ be
the module of names for elements of $\ck M$, modulo equality forced by
$1_B$. The fibres of a continuous map give a finite clopen partition
of $S$. Its labels determine a name, identifying $C_B(M)$ with the
finite-range part of $D_B(M)$. Put $U_B(M)=D_B(M)/C_B(M)$.

The isomorphism
$\cExt^1_{\cAb}(\cc A,\cc\Z)(S)\simeq\Ext^1_{\Z}(A,C_B(\Z))$
is due to \BLS{} \cite[Lemma~11.1]{BLS}. Here the distinction
between names and finite-range names matters even for integers
\cite[remarks after Theorem~8.11]{BLS}. Given a named extension class, apply Theorem~\ref{thm:round} inside the Boolean universe. By
\eqref{eq:round}, the name $\rho(t)$ has finite range for each $t$.
The resulting functions on $S$ satisfy every additivity equation,
since the inclusion $C_B(\Z)\hookrightarrow D_B(\Z)$ is injective.
Thus $\rho$ defines a map $K\to C_B(\Z)$ representing a section over
$S$ with the prescribed image.

Now suppose a map $K\to C_B(\Z)$ extends over $F$ with values in
$D_B(\Z)$. Can one keep its values on $K$ fixed and bound the values
of the extension on each free generator? The obstruction is the
left term in the exact sequence of Theorem~\ref{thm:integral},
\[
 0\longrightarrow
 \frac{\Hom(A,U)}{p_*\Hom(A,D)}
 \longrightarrow \Ext^1_{\Z}(A,C)
 \xrightarrow{\ \theta^1\ } \Ext^1_{\Z}(A,D)
 \longrightarrow 0,
\]
where $C,D,U$ refer to $\Z$ and $p:D\to U$ is the quotient.
The last group consists of names for classes computed \emph{after}
forcing. The quotient on the left depends only on
$T=A/A_{\mathrm{tor}}$, since $D$ and $U$ are torsion-free.

For example, let $A=\Q$. Euclidean division makes $U$ uniquely
divisible, while no nonzero element of $D$ is divisible by every
positive integer. Thus the kernel is $U$, nonzero for every infinite
$B$. Yet each of its elements becomes zero on a partition of unity
in $B$, simply by deciding one integer name. Such a partition gives
clopens with dense union in $S$. Their union can miss points of $S$.

For $A=\Q^{(\kappa)}$ the kernel is $U^\kappa$. To kill a tuple we
need one partition on each piece of which every coordinate has finite
range. The existence of such a partition for every tuple is precisely
weak $(\kappa,\omega)$-distributivity (Theorem~\ref{thm:qtest}).
What simultaneous bounds are needed for a general source?

\subsection{The local kernel}

Call a kernel class \emph{locally zero} if it vanishes on some Boolean
partition. Write $\mathcal K_B^{\loc}(T)$ for the sheaf obtained from
the kernels on the clopens by allowing all such partitions as covers.
Its vanishing means that every kernel class is locally zero, also
after restriction to each relative algebra. Varying the algebra and
fixing it lead to different conditions on $T$.

\begin{theorem}\label{thm:overview}
Let $T$ be torsion-free.
\begin{enumerate}
\item The maps $\theta^1_{T,\Z}$ are injective for all $B$ if and
only if $T$ is free. The local kernel vanishes for every $B$ if
and only if $T$ is the direct sum of a finite-rank group and a free group.
\item For countable $T$ and fixed $B$, the local kernel vanishes if
and only if either $T$ has this decomposition or $B$ is
$\omega^\omega$-bounding.
\item For the Boolean completion of $\kappa^{<\omega}$, $\kappa$ infinite,
and any $T$, the local kernel vanishes if and only if
\[
 T\simeq H\oplus G,\qquad \operatorname{rank} H<\omega,\qquad
 \Ext^1_{\Z}(G,\Z^{(2^\kappa)})=0 .
\]
The case $\kappa=\omega$ gives the Cohen algebra.
\end{enumerate}
\end{theorem}

Theorems~\ref{thm:source}, \ref{thm:countable} and \ref{thm:collapse}
prove these assertions. The common question is how closely an integer
assignment on a rational basis $X\subseteq T$ can be approximated by
an integral character of $T$. For finite $E\subseteq X$ let $\Lambda_E$
consist of the integer assignments on $E$ that extend to a homomorphism
$T\cap\operatorname{span}_{\Q}(E)\to\Z$. A tuple of integer names
$(d_x)_{x\in X}$ represents a kernel class. On a condition $c>0$ that
class is zero precisely when some $g:X\to\omega$ in $V$ has the following
property. For every finite $E$, each possible value $v$ of $d|_E$
below $c$ satisfies
\[
                |v_x-w_x|\le g_x\quad(x\in E)
                \qquad\text{for some }w\in\Lambda_E .
\]
The approximant can depend on $v$ and $E$. The bound $g_x$ must work
for all finite sets containing $x$. Compactness turns these finite
tests into a single character in the extension. Taking the join of
the conditions obtained as $g$ varies gives the exact Boolean value of
local vanishing (Theorem~\ref{thm:fixedB}). An equivalent description
uses closed subgroups of $\widehat{\Z}^{\,X}$
(Theorem~\ref{thm:profinite}).

How much of this information can one recover from a cardinal?
Write $\lambda=\operatorname{nfrk}(T)$ for the least rank of a
complement to a free summand. If every Whitehead group is free, as
in $V=L$, the local kernel vanishes exactly when $B$ is weakly
$(\lambda,\omega)$-distributive (Theorem~\ref{thm:rank}). This
condition is automatic for finite $\lambda$. Proposition~\ref{prop:indep}
gives a model in which every atomless $B$ admits groups of equal
nonfree rank with opposite answers.

Under Martin's Axiom and $\neg\mathsf{CH}$ we construct a Mathias
forcing for which the decomposition in Theorem~\ref{thm:overview}(iii)
has a different coefficient group. For $\operatorname{nfrk}(T)<2^{\aleph_0}$ the
condition on $G$ becomes $\Ext^1(G,\Z^{(\aleph_0)})=0$
(Theorem~\ref{thm:mathias}). This forcing and Cohen forcing give
opposite answers for one group of size $\aleph_1$
(Corollary~\ref{cor:contrast}).

\subsection{The comparison in other degrees}

For left modules over a ring $R$ there are two maps
\begin{equation}\label{eq:three}
 C_B\big(\Ext^n_R(A,M)\big)
 \xrightarrow{\ \alpha^n\ } \Ext^n_R(A,C_B(M))
 \xrightarrow{\ \theta^n\ } \Ext^n_R(A,D_B(M)).
\end{equation}
On the left a finite partition chooses among ground-model classes.
In the middle a partition can be chosen separately for each generator
of a resolution. On the right even the set of cochains can grow in
the extension. For $A=(\Z/2)^{(\kappa)}$ and $M=\Z$, the local
isomorphism test for $\alpha^1$ says that forcing adds no subsets of
$\kappa$ (Theorem~\ref{thm:dist}). This differs from the test for
$\theta^1$ on $\Q^{(\kappa)}$.

Sections~\ref{sec:site} and~\ref{sec:derived} construct the comparison
and identify its cone with $\RH_R(A,U_B(M))$ for discrete modules.
Localization on the slice over $S$ gives the corresponding triangle
for arbitrary condensed sources. The integral classification uses
only the discrete comparison, the exact sequence of
Theorem~\ref{thm:integral} and the local interpretation in
Section~\ref{sec:dist}. For general coefficients the cone leads to
separate criteria for surjectivity and injectivity
(Section~\ref{sec:kernel}). Sections~\ref{sec:tower} and~\ref{sec:ring}
show how a tower of free groups detects eventual bounds and how one
Cohen real detects failure of left Noetherianity. For locally compact
abelian coefficients, the three summands in \eqref{eq:lca-test} test
whether lifts exist along the rationals, along the Pr\"ufer groups
and at each finite order. Theorem~\ref{thm:lca-criterion} shows why
these countable tests suffice for arbitrary discrete sources.

\paragraph{Background and conventions.}
Unger and Wei \cite[Theorems~2.7 and~2.15]{UW} express the condensed
and forced Whitehead conditions using families of partial
homomorphisms. Bannister and Basak \cite[pp.~2, 40]{BB} attribute
the geometric morphism for a fixed Boolean algebra to an unpublished
note of Reid Barton. We give a construction on clopens and use its
slice version to compare derived morphisms.

We work in $\mathsf{ZFC}$ unless stated otherwise. Rings are associative
with identity, modules are left modules by default, and Hom and Ext
of abelian groups are over $\Z$. We use cohomological grading. For each comparison fix an uncountable
strong limit cardinal $\vartheta>|S|$ and work on a small skeleton
of the site of compact Hausdorff spaces of cardinality $<\vartheta$
\cite[Lectures~I--II]{Sch}. We may choose $\vartheta$ large enough for
all test spaces in a given argument. Ground-model index sets are
checked even if their cardinalities change.

\section{Sections on clopens and Boolean names}\label{sec:site}

Let $S_b=\{s\in S:b\in s\}$, the Stone space of $B\rest b=\{c:c\le b\}$.
For any partition $\mathcal P$ of $b$ into nonzero elements, the $S_p$,
$p\in\mathcal P$, have dense union in $S_b$. Indeed, every $0<c\le b$
meets some $p$. If $\mathcal P$ is infinite, compactness prevents this
union from being all of $S_b$. Assigning a different integer to each
piece of a countably infinite partition gives a function on a dense
open set which cannot extend continuously over $S_b$.

Two topologies on the poset $B$ express this distinction. The
\emph{finite topology} takes finite partitions as basic covers. In the
\emph{Boolean topology} any family below $b$ with join $b$ covers $b$.
Here too partitions suffice. Well-order the family and subtract from
each member the join of its predecessors, discarding zeros.

\subsection{From one topology to the other}

For a sheaf $P$ in the finite topology, write $aP$ for its Boolean
sheafification. If $\fpart(b)$ denotes the partitions of $b$ ordered
by refinement, then
\begin{equation}\label{eq:parts}
 (aP)(b)=\colim_{\mathcal P\in\fpart(b)}
                  \prod_{p\in\mathcal P}P(p).
\end{equation}
The transition maps restrict each section to the new pieces. Two
partitions have a common refinement by intersections. Thus two families
give the same element precisely when their restrictions agree on a
common refinement. To glue such elements along a partition, represent
each by a family on a finer partition and take the union of the finer
partitions. The same procedure applied to equalities proves uniqueness.
This gives a Boolean sheaf, and gluing the images of representatives
extends any map from $P$ to a Boolean sheaf uniquely across $P\to aP$.

For abelian groups, exactness on the finite site can be tested on
sections, since lifts on a finite partition glue. Products and filtered
colimits in $\Ab$ are exact, so \eqref{eq:parts} is exact even after
evaluation at $b$. In particular, a section maps to zero if and only
if it restricts to zero on some partition.

For a condensed set $Y$ let $Y_B(b)=Y(S_b)$. The functor
$Y\mapsto Y_B$ to sheaves for the finite topology preserves finite
limits and all colimits. To see this, present condensed sets on
extremally disconnected compacta, with finite clopen partitions as
covers \cite[Lecture II, Proposition~2.7]{Sch}. Limits are objectwise.
To form a colimit, sheafify the presheaf colimit. At $S_b$ the
sheafification uses only its finite clopen partitions, all of which
belong to the subsite. A right adjoint to restriction sends a sheaf $P$
to the functor assigning to $T$ the families
\[
 (x_f\in P(b))_{f:S_b\to T},\qquad
 x_{f|_{S_c}}=x_f|_c\quad(c\le b).
\]
The formula is right Kan extension, and it carries finite disjoint
unions to products because a map into a disjoint union splits on a
clopen partition. Consequently
\[
 \Phi Y=aY_B
\]
is the inverse image of a geometric morphism $\Sh(B)\to\Cond$, where
$\Sh(B)$ always refers to the Boolean topology.

For a condensed module $Y$ over a discrete ring set
\[
 C_B Y=Y(S),\qquad D_B Y=(\Phi Y)(1),\qquad
 L_B Y=\Cone(C_B Y\longrightarrow D_B Y).
\]
Evaluation on an extremally disconnected compactum is exact on
condensed abelian groups \cite[Lecture II, Theorem~2.2]{Sch}.
Thus $C_B$ and $D_B$ are exact and act term by term on complexes.
We use cohomological grading, so for a single module the cone has
$C_B Y$ in degree $-1$ and $D_B Y$ in degree zero. If $Y$ comes from a
Hausdorff topological module, agreement on a dense union of clopens
implies equality, and we write $U_B Y=D_B Y/C_B Y$. We suppress the
underline in these functors when applied to a discrete module $\cc M$.

\begin{lemma}\label{lem:compact}
Let $K$ be compact Hausdorff. For each partition $\mathcal P$ of $b$,
restriction gives a bijection
\[
 C(S_b,K)\longrightarrow\prod_{p\in\mathcal P}C(S_p,K).
\]
In particular $C_BK=D_BK$ for compact Hausdorff module coefficients.
\end{lemma}

\begin{proof}
The maps on the right give a continuous map on the open dense union.
The closure of its graph in $S_b\times K$ projects onto $S_b$ by
compactness. This projection admits a section by projectivity of
extremally disconnected compacta \cite[Lecture II]{Sch}. Over the
open union the graph was already closed relative to that union
times $K$, so the second coordinate of the section extends the given
map. Density gives uniqueness.
\end{proof}

\subsection{What the sections name}

For a name $\dot H$ for an abelian group, $\des_B\dot H$ consists of
names forced to belong to $\dot H$, modulo equality forced by $1_B$.
There is a set of representatives obtained by mixing names in the
domain of $\dot H$ along partitions. Below $b$ use the same definition
for $B\rest b$. Mixing on partitions gives the sheaf condition. We
use the equivalence between Boolean sheaves and names with maps modulo
forced equality \cite[p.~2]{BB}. Under this equivalence descent takes
global sections.

A forced equation computes a kernel, and the maximum principle supplies
a name for a preimage whenever membership in the image is forced.
Hence descent is exact on modules. In particular
\begin{equation}\label{eq:exactdesc}
 H^i(\des_B\dot V^\bullet)\simeq \des_B H^i(\dot V^\bullet)
\end{equation}
for any name for a complex. Moreover, $\des_B\dot H=0$ precisely when
$1_B\Vdash\dot H=0$. If some condition forces nonvanishing, mix a
nonzero element there with zero on the complement.

For a discrete module $M$, the sheaf $\Phi\cc M$ corresponds to
$\ck M$. In fact a name $\dot m$ for a member of $\ck M$ determines
the partition, with zeros allowed,
\[
 b_x=\bv{\dot m=\ck x}\qquad(x\in M).
\]
Conversely, mix the $\ck x$ with these weights. This is exactly
\eqref{eq:parts}, since a continuous map $S_p\to M$ becomes constant
on a finite partition of $p$. Thus $D_B(M)=\des_B\ck M$, and $C_B(M)$
consists of the names with just finitely many nonzero weights. The
coefficient sequence
\begin{equation}\label{eq:sescoef}
 0\longrightarrow C_B(M)\xrightarrow{i}D_B(M)
 \xrightarrow{p} U_B(M)\longrightarrow0
\end{equation}
is a short exact sequence of exact functors, by the snake lemma.
For finite $B$ the quotient is always zero. For infinite $B$,
\begin{equation}\label{eq:zeroU}
 U_B(M)=0\quad\Longleftrightarrow\quad M\text{ is finite}.
\end{equation}
Indeed, one can choose countably many disjoint nonzero elements, either
among the atoms or by repeatedly splitting an atomless part. Add the
remaining complement to the first element. Distinct labels on this
partition give an infinite-range name whenever $M$ is infinite.

For a locally compact Hausdorff group $Y$, $\Phi Y$ represents the
canonical interpretation of $Y$ in the extension
\cite[Theorem~8.11 and the remarks following it]{BLS}. In that
description a point is locally represented by a ground-model continuous
map, with equality given by local agreement. Formula~\eqref{eq:parts}
assembles these maps into one name. In particular, the usual topology
on $\R$ gives the reals of the extension, whereas the discrete topology
gives $\ck\R$.

\section{The comparison for derived Hom}\label{sec:derived}

For a free group with basis $J$, a homomorphism is a tuple indexed by
$J$. After forcing, every entry may depend on the generic filter.
On the condensed side an entry still varies, but a discrete entry can
take only finitely many values. We will keep this description of the
map even when a resolution has generators in every degree.

We allow a small preadditive category $\cA$ in place of a ring. A
left $\cA$-module is an additive covariant functor to $\Ab$, and
$h_t=\cA(t,-)$ is free on one generator at $t$. A ring gives the
one-object case. For condensed modules the values lie in $\cAb$.
Internal Hom is taken in the enrichment over condensed abelian groups,
also when the ring is noncommutative. Write $\cc X$ for the complex
obtained by giving each term of $X$ the discrete topology.

\begin{theorem}[Derived comparison]\label{thm:derived}
Let $X$ be a ground-model complex of $\cA$-modules and $Y$ a complex
of condensed $\cA$-modules. Write $\dot Y$ for the name corresponding
to $\Phi Y$, taken objectwise. Without boundedness assumptions there
are functorial isomorphisms in $D(\Ab)$
\begin{align}
 \cE_B(X,Y)&:=\big(\RiH_{\cc{\cA}}(\cc X,Y)\big)(S)
                  \simeq\RH_{\cA}(X,C_B Y),\label{eq:cond}\\
 \cX_B(X,Y)&:=\des_B\!\left(\RH_{\ck{\cA}}(\ck X,\dot Y)^{V^B}\right)
                  \simeq\RH_{\cA}(X,D_B Y).\label{eq:bool}
\end{align}
In \eqref{eq:bool} we descend a complex computing derived Hom in the
Boolean universe. The coefficient map induces a natural triangle
\begin{equation}\label{eq:triangle}
 \cE_B(X,Y)\xrightarrow{\ \theta\ }\cX_B(X,Y)
       \longrightarrow\RH_{\cA}(X,L_B Y)
       \longrightarrow \cE_B(X,Y)[1].
\end{equation}
All maps commute with restriction to $S_b$. For $Y=\cc M$ we have
$\dot Y=\ck M$ and $L_B Y\simeq U_B(M)$, with $U_B$ applied termwise.
\end{theorem}

\subsection{Evaluation and a common resolution}

We first record how to evaluate internal derived Hom. For an extremally
disconnected compactum $T$, let $p_T:\Cond/T\to\Cond$ denote the
projection. On modules $p_T^*$ has an exact left adjoint $p_{T!}$.
For a module $N$ on the slice, sheafify the presheaf
\[
 U\longmapsto\bigoplus_{t:U\to T}N(U,t).
\]
Restriction sends each summand to the one indexed by the composite.
Mapping to a sheaf gives the adjunction, and the construction preserves
monomorphisms since both direct sums and sheafification do. Right
exactness follows by adjunction. In particular
$p_{T!}p_T^*Z=\Z[T]\otimes Z$, so tensoring with the free condensed
abelian group $\Z[T]$ is exact.

Resolve $Y$ by a homotopically injective complex in the Grothendieck
category of condensed modules \cite[Tag~079P]{Stacks}. The ordinary
internal Hom complex into this resolution computes internal derived
Hom. Indeed, evaluated on any such $T$ it is the ordinary Hom complex
from $\Z[T]\otimes Z$ into the resolution and therefore sends
quasi-isomorphisms in $Z$ to quasi-isomorphisms. Evaluation on these
$T$ is exact and detects acyclicity. We obtain
\begin{equation}\label{eq:evalslice}
 \big(\RiH_{\cc{\cA}}(Z,Y)\big)(T)
 \simeq\RH_{\cc{\cA}}(\Z[T]\otimes Z,Y)
 \simeq\RH_{p_T^*\cc{\cA}}(p_T^*Z,p_T^*Y).
\end{equation}
For the last isomorphism, $p_T^*$ preserves homotopically injective
complexes because its left adjoint is exact.

\begin{proof}[Proof of Theorem~\ref{thm:derived}]
Choose a semi-free resolution $P\to X$. This means that $P$ has a
graded basis of representable generators attached in stages, with the
differential of each generator in the preceding stages. The following
construction, a special case of \cite[\S3.1]{Keller}, explains why this
particular choice works both before and after forcing.

Begin with a generator mapping to each cycle of $X$ at each object and
in each degree. Given a stage $P_r\to X$, for every cycle $z$ of $P_r$
and every $y$ in $X$ with $dy$ equal to the image of $z$, add $e$ with
$de=z$ mapping to $y$. This gives $P_{r+1}$. In the union over $r<\omega$
every cycle mapping to a boundary is a boundary, since it occurs at a
finite stage. Taking all labels makes the construction functorial.

For a map $f:P\to V$ to an acyclic complex, a homotopy $h$ with
$f=dh+hd$ extends across a new generator $e$ by solving
$dh(e)=f(e)-h(de)$. The right side is a cycle and hence a boundary.
Applying the same argument to shifts proves homotopical projectivity.
More generally the argument works for a graded split filtration with
successive quotients coproducts of shifts of projectives, by lifting
through the surjections onto cycles. No induction on cohomological
degree is needed.

The checked filtration remains semi-free, since finite expressions in
the basis are absolute. Acyclicity of the cone of $P\to X$ is absolute
as well, since it asks for witnesses in fixed terms of that complex.
Thus $\ck P$ resolves $\ck X$ in the extension. On the condensed side
discretization is exact and preserves coproducts. By \eqref{eq:evalslice}
we may use $\Z[S]\otimes\cc P$ to resolve $\Z[S]\otimes\cc X$.
Its cells $\Z[S]\otimes\cc{h_t}$ are projective because mapping out
of them evaluates at $(t,S)$. The filtration argument applies again.

Index the generators of $P$ by $j$, with degree $d_j$ and object $t_j$.
In degree $q$ the two mapping complexes now have terms
\begin{equation}\label{eq:coordinates}
 \prod_j C_B(Y^{d_j+q}(t_j))
 \qquad\text{and}\qquad
 \prod_j D_B(Y^{d_j+q}(t_j)).
\end{equation}
For the second formula, evaluation of a named map at each checked
generator gives a tuple of names. Conversely, choose representatives
for all entries and form a name for the indexed family. It extends
uniquely to a graded map in the extension. Thus the entire product
occurs, even if the extension has new tuples. For a map $f$ of
degree $q$ the differential $d_Y f-(-1)^q f d_P$ uses only finitely
many entries at each generator. These are precisely the differentials
in $\Hom^\bullet_{\cA}(P,C_B Y)$ and $\Hom^\bullet_{\cA}(P,D_B Y)$.

This proves \eqref{eq:cond} and \eqref{eq:bool}, with cohomology on
the Boolean side given by \eqref{eq:exactdesc}. The comparison applies
$C_B\to D_B$ to each entry. Taking cones commutes with
$\Hom^\bullet_{\cA}(P,-)$, giving \eqref{eq:triangle}. The formulas
commute with chain maps. If $f,g:X\to X'$ are homotopic, the maps
$P(f),P(g)$ become homotopic after composition with $P(X')\to X'$.
They are therefore already homotopic, since
$\Hom^\bullet_{\cA}(P(X),-)$ preserves quasi-isomorphisms. The same
argument shows that a quasi-isomorphism induces a homotopy equivalence
of resolutions. Restriction to $S_b$ meets each Boolean value with $b$.
Finally \eqref{eq:sescoef}
identifies the cone for discrete coefficients.
\end{proof}

For a complex of compact Hausdorff coefficients, Lemma~\ref{lem:compact}
already makes the comparison an isomorphism on sections. For discrete
coefficients the size of the product in \eqref{eq:coordinates} will
control what happens after sheafification.

\subsection{Limits and tensor products}\label{sub:other}

Let $I$ be a small category. In the linearization $\Z[I]$, mapping
from the constant diagram $\Z$ computes the limit. The bar resolution
of this diagram has in homological degree $r$ the sum of $h_{i_r}$
over the strings $i_0\to\cdots\to i_r$. At $i$ its augmented complex
contracts by appending the terminal object of $I/i$. For a ground-model
diagram $Y$ of abelian groups, Theorem~\ref{thm:derived} gives
\begin{equation}\label{eq:limcompare}
 \big(\mathbf R\!\lim_I \cc Y\big)(S)\simeq
 \mathbf R\!\lim_I C_B Y\longrightarrow
 \mathbf R\!\lim_I D_B Y
 \simeq\des_B\!\left((\mathbf R\!\lim_{\ck I}\ck Y)^{V^B}\right).
\end{equation}
The cone is $\mathbf R\!\lim_I U_B Y$. In particular, the index
category in the extension is the checked category, even if the
formula defining $I$ would give more objects there. For a group viewed
as a one-object category this gives group cohomology. Replacing the
constant diagram by $X$ gives the derived limit with weight $X$.

What changes for a tensor product? For ground-model complexes $N$ of
right modules and $M$ of left modules put $H=H^n(N\otL_{\cA}M)$.
The comparison in degree $n$ reduces to
\begin{equation}\label{eq:tor}
 C_B(H)\lhook\joinrel\longrightarrow D_B(H).
\end{equation}
Indeed, replace $N$ by a semi-free resolution. Each cell tensors by
evaluation. The filtration and exactness of filtered colimits then show
that tensoring with the resolution preserves quasi-isomorphisms, also
after discretization. The tensor complex is built from direct sums
and relations involving finitely many terms. These operations commute
with discretization and give the checked tensor complex in the
extension, where the cohomology is $\ck H$. This proves \eqref{eq:tor}
for derived tensor products and hence for Tor, group homology and
derived colimits with constant right weight. Boolean sheafification
makes \eqref{eq:tor} an isomorphism.

\subsection{An exact localization on the slice}\label{sub:slice}

For a general condensed source the same generators need no longer
compute both sides. Formula~\eqref{eq:evalslice} suggests working on
the slice, where evaluation on $S$ has already become ordinary Hom.
We give the argument for a ring $R$. An additional object index gives
the same construction for $\cA$.

Write $p=p_S$ and $R_S=p^*\cc R$. Restrict a sheaf on $\Cond/S$ to
the objects $S_b\hookrightarrow S$ and then apply $a$. This defines
\[
 j^*:\Cond/S\longrightarrow\Sh(B),\qquad
 j^*p^*=\Phi,\qquad j^*R_S=\ck R.
\]
The construction of Section~\ref{sec:site} with all maps over $S$
shows that $j^*$ is a geometric inverse image. For $t:T\to S$ the
object $j^*(T,t)$ is the fibre of $\Phi T\to\Phi S$ over the section
defined by $\id_S$. Indeed, on each $S_b$ this fibre before
sheafification consists of the maps to $T$ over $S$, and sheafification
preserves finite limits.

\begin{proposition}\label{prop:localization}
On modules over $R_S$ and $\ck R$ both functors in $j^*\dashv j_*$
are exact, and the counit is invertible. Thus $j_*$ is fully faithful,
also on unbounded derived categories.
\end{proposition}

\begin{proof}
The inverse image is exact. For a Boolean module $N$, apply adjunction
to the free module on $(T,t)$ in the slice to obtain
\begin{equation}\label{eq:right}
 (j_*N)(T,t)=
 \Hom_{\Sh(B)}\big(j^*(T,t),\,|N|\big),
\end{equation}
where $|N|$ is the underlying sheaf of sets. For $S_b\hookrightarrow S$
the interpreted fibre is the subterminal $b$, so the answer is $N(b)$.
These identifications respect restriction and give the inverse of
the counit.

In $\Sh(B)$ every epimorphism of sets splits. Indeed, cover the target
by the images of all its sections over subterminals. These images are
subterminal. Its lattice of subobjects is a complete Boolean algebra,
so subtracting preceding joins in a well-order gives a disjoint cover
by subterminals. On each piece a local lift exists on a cover. Refine
to a partition, glue the lifts, then glue over the disjoint cover.
Consequently an epimorphism of modules induces a surjection in
\eqref{eq:right}, since a section of the underlying map of sets
suffices there. This proves exactness of $j_*$. Both functors therefore
preserve quasi-isomorphisms, and their unit and counit still define
an adjunction after passage to the derived categories.
\end{proof}

\begin{theorem}[Comparison on the slice]\label{thm:slice}
For complexes $X,Y$ of condensed $\cc R$-modules put
\[
 \mathcal L_S Y=\Cone\big(p^*Y\longrightarrow j_*j^*p^*Y\big).
\]
There is a natural triangle in $D(\Ab)$
\begin{equation}\label{eq:slicetriangle}
\begin{aligned}
 \big(\RiH_{\cc R}(X,Y)\big)(S)
 &\longrightarrow \des_B\!\left(\RH_{\ck R}(\Phi X,\Phi Y)^{V^B}\right)\\
 &\longrightarrow \RH_{R_S}(p^*X,\mathcal L_S Y)
 \longrightarrow \big(\RiH_{\cc R}(X,Y)\big)(S)[1].
\end{aligned}
\end{equation}
Here $j^*\mathcal L_S Y=0$. On cohomology the first map respects
composition, in particular Yoneda products. For a discrete source the
triangle identifies with \eqref{eq:triangle}.
\end{theorem}

\begin{proof}
Apply $\RH_{R_S}(p^*X,-)$ to the triangle of the unit. By
\eqref{eq:evalslice} the first term is the indicated evaluation.
By Proposition~\ref{prop:localization} the second is
$\RH_{\Sh(B),\ck R}(\Phi X,\Phi Y)$. Indeed, $j_*$ preserves
homotopically injective complexes since $j^*$ is exact.

To compute this second term, form a semi-free resolution of $\Phi X$
inside the Boolean universe. The construction in the proof of
Theorem~\ref{thm:derived} uses stages indexed by the natural numbers.
Viewed externally in Boolean sheaves, the filtration still exhausts
the complex, since an internal natural number is locally a fixed
natural number. Similarly, its successive quotients are direct sums
over ordinary degrees of shifts of free modules on Boolean sets.
These free modules are projective by the splitting of epimorphisms
of sets used in \eqref{eq:right}. The graded splittings persist, so
the homotopy argument of Theorem~\ref{thm:derived} gives an externally
homotopically projective resolution. Its external Hom complex consists
of the global sections of the internal Hom complex. This is the descent
in \eqref{eq:slicetriangle}.

Applying $j^*$ makes the unit invertible by the counit identity.
On derived morphisms the comparison simply applies $j^*$, so it
preserves composition. For $X$ discrete, pull the discretized resolution
of Theorem~\ref{thm:derived} to the slice. Each generator is now free
on $\id_S$, a projective test object of the slice whose interpreted
fibre is a singleton. On that generator the unit induces precisely
$C_B Y\to D_B Y$. This recovers \eqref{eq:coordinates} and its cone.
\end{proof}

For $c\le b$ the same construction over $S_b$ restricts to the one
over $S_c$. Indeed, the decomposition $S_b=S_c\amalg S_{b\wedge\neg c}$
splits both the slice and the Boolean topos into products, and the
unit map acts componentwise. Thus in each degree we can sheafify
the comparison on the clopens for the Boolean topology. We call the
result the \emph{local comparison}.

\begin{example}\label{ex:arbsource}
Take an infinite profinite space $T$ with a nonisolated point $t_0$.
For $X=\Z[T]$ and $Y=\cc{\F_2}$ even local surjectivity in degree zero
fails. In the Boolean universe the characteristic function of the
singleton of the constant point $t_0$ in $\Phi T$ extends to a
homomorphism on $\Phi X=\Z[\Phi T]$. A lift over $S_b$, $b>0$, would
be a continuous function $S_b\times T\to\F_2$. Restriction to each
constant point $t$ would have to be the constant function with value
$\mathbf 1_{\{t_0\}}(t)$, since distinct constant points remain
distinct and finite-range names embed. At any point of $S_b$ this
would give a discontinuous function of $t$.
\end{example}

\begin{theorem}[Uniformity in the condensed source]\label{thm:all-cond}
Fix $B$ and a complex $Y$ of condensed $\cc R$-modules. Consider the
requirement that the first map of \eqref{eq:slicetriangle} induce an
isomorphism in degree zero for every complex $X$.
\begin{enumerate}
\item For infinite $B$ this is equivalent to $Y\simeq0$.
\item For finite $B$ it is equivalent to the unit
$Y\to\nabla(Y(*))$ being a quasi-isomorphism. Here $(\nabla M)(T)$
is the module of all functions from the underlying set of $T$ to $M$.
\end{enumerate}
\end{theorem}

\begin{proof}
For infinite $B$ choose a nonisolated $s_0\in S$. The constant section
at $s_0$ and the diagonal are two sections of $p^*S$. Pulling back to
the point $s_0:*\to S$ identifies them. Applying $j^*$ makes their
equality value zero, since no nonempty clopen has inclusion constant
at $s_0$, even on a Boolean cover.

Set $X=\Z[S]\otimes Y$. The two sections give maps
$u_0,u_\eta:p^*Y\to p^*X$. Internally $\Phi X$ is a sum of copies
of $\Phi Y$ indexed by $\Phi S$. Project onto the summand at the
constant $s_0$, using decidable equality in the Boolean topos. By
surjectivity for $X$ this projection lifts to a derived map
$v:p^*X\to p^*Y$. Injectivity for the source $Y$ gives
$vu_0=\id$ and $vu_\eta=0$. Pullback to $s_0$ then gives $\id_Y=0$.
The zero complex plainly satisfies the requirement.

For finite $B$ work on each atom. The comparison evaluates derived
morphisms at the point. Evaluation there is exact and has exact right
adjoint $\nabla$, by restriction to all ordinary points and exactness
of products. By adjunction the comparison on each atom applies
$\Hom_{D(\cc R)}(X,-)$ to the displayed unit. Yoneda proves (ii).
\end{proof}

Thus for infinite $B$ even the two sources $Y$ and $\Z[S]\otimes Y$
suffice to rule out every nonzero target. We return to discrete
sources, for which the effect of the comparison is entirely in the
coefficients.

\section{The kernel and the two coefficient tests}\label{sec:kernel}

For modules in degree zero write $\cE_B^n$ and $\cX_B^n$ for the
cohomology groups in Theorem~\ref{thm:derived}. When $M$ is discrete,
a class in $\cE_B^1(A,M)$ dies under comparison precisely when it
is a pullback of \eqref{eq:sescoef} along some $A\to U_B(M)$. Two
maps give the same class when their difference lifts to $D_B(M)$.
More generally the exact sequence of \eqref{eq:triangle} gives, for
$n\ge1$,
\begin{align}
 \ker\theta^n_{A,M}
 &\simeq \coker\big(\Ext^{n-1}_R(A,D_B(M))
                  \to\Ext^{n-1}_R(A,U_B(M))\big),\label{eq:ker}\\
 \coker\theta^n_{A,M}
 &\simeq \ker\big(\Ext^n_R(A,U_B(M))
                     \to\Ext^{n+1}_R(A,C_B(M))\big).\label{eq:coker}
\end{align}
We first compute the integral case. It explains how surjectivity can
hold for every source while injectivity fails already for $\Q$.

\subsection{Division of integer names}

\begin{theorem}\label{thm:integral}
Set $C=C_B(\Z)$, $D=D_B(\Z)$ and $U=U_B(\Z)$. There is an exact sequence
natural in $A$,
\begin{equation}\label{eq:kerZ}
 0\longrightarrow \frac{\Hom(A,U)}{p_*\Hom(A,D)}
 \longrightarrow \cE_B^1(A,\Z)\xrightarrow{\ \theta^1_{A,\Z}\ }
 \cX_B^1(A,\Z)\longrightarrow0.
\end{equation}
The kernel of $\theta^1_{A,\Z}$ is divisible, so the sequence splits
for each $A$. For infinite $B$ no section can be chosen naturally in $A$.
\end{theorem}

\begin{proof}
Given $d\in D$ and $n\ge1$, divide in the Boolean universe. In
$d=nq+r$ the remainder has only $n$ possible values, so $r\in C$.
Also $nd\in C$ implies $d\in C$, since multiplication by $n$ is
injective on integers. Hence $U$ is uniquely divisible. In particular
$U$ is injective, and \eqref{eq:ker}--\eqref{eq:coker} give
\eqref{eq:kerZ}. The left term, as a quotient of a rational vector
space, is divisible and therefore injective.

Any possible value of an element of $\bigcap_{n\ge1}nD$ is divisible
by every positive integer. Thus this intersection is zero and
$\Hom(\Q,D)=0$. Evaluation at $1$ now gives
\[
 \ker\theta^1_{\Q,\Z}\simeq\Hom(\Q,U)\simeq U.
\]
For infinite $B$ this group is nonzero by \eqref{eq:zeroU}.
Theorem~\ref{thm:natural} below, proved independently of this theorem,
then rules out a natural section.
\end{proof}

In the presentation of Theorem~\ref{thm:round} the surjection can be
seen directly. Project a representative $K\to D$ to $U$ and extend
the result over $F$ by injectivity. Lift this extension to $D$ by
freeness of $F$ and subtract its restriction to $K$ from the original
representative. The difference lands in $C$. Thus the whole class
lifts, giving a second proof of \eqref{eq:conjecture}.

\begin{corollary}\label{cor:truth}
Let $b=\bv{\Ext^1(\ck A,\ck\Z)\ne0}$. A single section
$\xi\in\cE_B^1(A,\Z)$ can be chosen so that
\[
 \xi|_{S_c}\ne0\quad\Longleftrightarrow\quad c\wedge b\ne0
 \qquad(c\in B).
\]
Consequently $|\cE_B^1(A,\Z)|\ge |B\rest b|$. If
$\cE_B^1(A,\Z)=0$, then $1_B$ forces $\ck A$ to be Whitehead.
\end{corollary}

\begin{proof}
For $b=0$ take $\xi=0$. Otherwise choose a name forced to be a nonzero
class below $b$, lift by \eqref{eq:kerZ} there and extend by zero to
$S$. On any nonzero $d\le b$ the image still witnesses nonvanishing.
Cutting $\xi$ down to $S_c$ for $c\le b$ and extending by zero gives
distinct sections, since two different cuts disagree on a nonempty
clopen in their symmetric difference.
\end{proof}

The existence of a nonzero section by itself does not imply that
$b>0$ \cite[discussion after Corollary~9.3]{BLS}. Even a section in the
kernel can be nonzero on every nonempty clopen, as the Cohen example
after Theorem~\ref{thm:qtest} will show.

\subsection{Surjectivity detected on cyclic modules}

The argument with remainders depends on the finiteness of $\Z/n\Z$.
For a left Noetherian ring the groups playing the same role in degree
$n$ are the $\Ext^n_R(R/I,M)$.

\begin{lemma}\label{lem:fp}
Suppose $P$ has a free resolution of finite rank in each degree.
For $T=C_B,D_B,U_B$ and $j\ge0$ there are natural isomorphisms
\[
 \Ext^j_R(P,T(M))\simeq T\big(\Ext^j_R(P,M)\big).
\]
Under these isomorphisms $\theta^j_{P,M}$ includes the finite-range
names into all names.
\end{lemma}

\begin{proof}
Applying Hom to the resolution gives finite powers of $M$ and
differentials given by finite matrices. Each of the three functors
respects these matrices on underlying additive groups and commutes
with cohomology by exactness.
\end{proof}

\begin{theorem}\label{thm:cyclic}
Let $R$ be left Noetherian, $B$ infinite and $n\ge1$. The following
conditions are equivalent.
\begin{enumerate}
\item $\theta^n_{A,M}$ is surjective for every left module $A$.
\item $\Ext^n_R(R/I,M)$ is finite for every left ideal $I$.
\item $\injdim_R U_B(M)\le n-1$.
\end{enumerate}
If they hold, $\theta^j_{A,M}$ is an isomorphism for every $j>n$
and every $A$.
\end{theorem}

\begin{proof}
Since $R$ is left Noetherian, successive syzygies of $R/I$ can be
taken finitely generated. Lemma~\ref{lem:fp} and \eqref{eq:zeroU}
show that (i) implies (ii) and that (ii) amounts to vanishing of
$\Ext^n_R(R/I,U_B(M))$ for all $I$. Dimension shifting and Baer's
criterion identify this last condition with (iii). Now
\eqref{eq:ker}--\eqref{eq:coker} give (i) and the claim for $j>n$.
\end{proof}

For left Noetherian $R$ and infinite $B$, including $I=0$ in the
degree-zero test gives
\begin{equation}\label{eq:dimension}
 \injdim_R U_B(M)=
 \sup\{j\ge0:\Ext^j_R(R/I,M)\text{ is infinite for some left ideal }I\},
\end{equation}
where $\injdim 0=\sup\varnothing=-\infty$. For $R=\Z$ the degree-one
test is finiteness of $M/nM$ for every positive integer $n$.

\begin{example}\label{ex:polynomial}
Take $R=\F_q[x_1,\ldots,x_d]$, $d\ge1$, and $M=R$. For $1\le n<d$
the Koszul resolution gives
$\Ext^n_R(R/(x_1,\ldots,x_n),R)\simeq R/(x_1,\ldots,x_n)$,
an infinite group. In degree $d$ let $N=\Ext^d_R(R/I,R)$.
It is finitely generated and vanishes upon localization at any prime
of height less than $d$, since the regular local ring there
has global dimension equal to the height of the prime. If $N\ne0$, the finite type algebra
$R/\Ann N$ has dimension zero, hence is finite over $\F_q$
\cite[Tags 00OP, 065U and 0ALW]{Stacks}. Thus $N$ is finite and the
first positive degree of uniform surjectivity for infinite $B$ is $d$.
\end{example}

\subsection{Injectivity and descending chains}

Injectivity in degree one asks whether every map to the quotient in
\eqref{eq:sescoef} lifts. This question can be decided by the solution
sets of finite systems of equations, even over a non-Noetherian ring.

A unary positive primitive (pp) formula $\varphi$ describes the possible
values of one coordinate of a solution of a finite homogeneous linear system over
$R$, with the other coordinates existentially quantified. Write
$\varphi(M)$ for its additive solution group. Over $\Z$, for example,
$\exists y\ (x=ny)$ defines $nM$. A module is pure-injective if every
finitely solvable system of linear equations with constants in it
has a simultaneous solution there. Equivalently, every pure embedding
of the module splits. A module is $\Sigma$-pure-injective if every
direct sum of copies of it is pure-injective. This is equivalent to
the descending chain condition on unary pp subgroups
\cite[Theorem~6]{HZ}.

\begin{lemma}\label{lem:pp}
The inclusion $C_B(M)\hookrightarrow D_B(M)$ is pure, and
\[
 \varphi(C_B(M))=C_B(\varphi(M)),\qquad
 \varphi(D_B(M))=D_B(\varphi(M))
\]
for every unary pp formula. If the unary pp subgroups of $M$ satisfy
the descending chain condition, then $C_B(M)$ is pure-injective.
\end{lemma}

\begin{proof}
A finite tuple of names is constant on each member of a common
partition. Thus solvability of a finite system in names amounts to
solvability in $M$ for every tuple of constants appearing on a
nonzero piece. For finite-range constants choose one solution for
each of the finitely many tuples and mix on their finite partition.
This gives purity and both identities.

The identities and the embedding by constants transfer the chain
condition to $C_B(M)$. To see its effect, well-order the unknowns
of a finitely solvable system. Having fixed earlier values while
preserving finite solvability, consider the possible values of the
next unknown for each finite subsystem with these substitutions.
They form nonempty cosets of unary pp subgroups, directed downwards
under inclusion. A minimal coset exists by the chain condition and is
contained in every other one. A value in it preserves finite solvability.
At a limit stage each finite test uses only values already fixed at
some earlier stage. Transfinite recursion therefore solves the system.
\end{proof}

\begin{theorem}\label{thm:mono}
For any ring $R$, infinite $B$ and module $M$, the following are
equivalent.
\begin{enumerate}
\item $\theta^1_{A,M}$ is injective for every $A$.
\item It is injective for every countably presented $A$.
\item $C_B(M)\hookrightarrow D_B(M)$ splits over $R$.
\item $M$ is $\Sigma$-pure-injective.
\end{enumerate}
\end{theorem}

\begin{proof}
In \eqref{eq:ker} take $A=U_B(M)$. Lifting its identity is equivalent
to splitting \eqref{eq:sescoef}, which in turn lifts every map.
This proves (i)$\iff$(iii). Lemma~\ref{lem:pp} gives (iv)$\Rightarrow$(iii),
and (i) implies (ii).

Suppose (iv) fails. Take pp formulas defining a strictly descending
chain on $M$. By conjoining each with its predecessors we obtain
formulas $P_j$ whose inclusions hold in every module and whose values
on $M$ are unchanged. Choose
\[
 m_j\in P_j(M)\setminus P_{j+1}(M)\qquad(j<\omega).
\]
Mix $m_j$ on a countable partition $(b_j)$ into nonzero pieces to
obtain $x\in D_B(M)$. Write $x_N\in C_B(M)$ for the truncation to
$j<N$, extended by zero. Consider the system
\begin{equation}\label{eq:pp}
 y-x_N\in P_N\qquad(N<\omega)
\end{equation}
with separate auxiliary variables for each formula. The tail
$x-x_N$ takes values in $P_N(M)$, so $y=x$ solves the system in
$D_B(M)$. For a solution in $C_B(M)$, taking $N=j+1$ would force
the values on $S_{b_j}$ to lie in $m_j+P_{j+1}(M)$. These cosets
are pairwise disjoint, since every later one lies in $P_{j+1}(M)$.
No finite-range solution exists.

To express the obstruction in Ext, move constants to the right and
take the free module $F$ on all the unknowns. Let $K$ be generated
by the left sides of the rows. Sending each row to its constant
defines a map $K\to C_B(M)$, since the solution in $D_B(M)$ respects
all relations and $C_B(M)$ embeds in $D_B(M)$. This map extends
over $F$ in $D_B(M)$ and has no extension in $C_B(M)$. Hence it gives
a nonzero kernel class for the countably presented module $F/K$,
contradicting (ii).
\end{proof}

\subsection{Natural sections in higher degrees}

The integral sequence splits separately for each $A$. A natural
splitting would impose another constraint, visible by applying
naturality to a single injective presentation.

\begin{theorem}\label{thm:natural}
Let $R$ be left Noetherian, $B$ infinite and $n\ge1$. Put $M_0=M$
and choose exact sequences $0\to M_j\to I_j\to M_{j+1}\to0$ with
$I_j$ injective. Then $\theta^n_{A,M}$ is injective for every $A$
exactly when $M_{n-1}$ is $\Sigma$-pure-injective. Moreover,
$\theta^n_{-,M}$ has a right inverse natural in $A$ exactly when
it is a natural isomorphism.
\end{theorem}

\begin{proof}
Lemma~\ref{lem:fp} applied to $R/I$ and Baer's criterion show that
$C_B$ and $D_B$ preserve injectives. Dimension shifting therefore
identifies our map naturally with $\theta^1_{-,M_{n-1}}$.
Theorem~\ref{thm:mono} proves the first assertion, and we may work
in degree one for the second.

Abbreviate $C=C_B(M)$ and $D=D_B(M)$, with inclusion $i:C\to D$.
Embed $D$ into an injective module $I$ and let $\eta\in\Ext^1_R(L,D)$
be the class of
\[
 0\to D\xrightarrow{j}I\xrightarrow{\pi}L\to0.
\]
A natural section $s$ gives $\pi^*s_L(\eta)=0$ since $\pi^*\eta=0$.
Exactness in the first argument gives $f:D\to C$ with
$s_L(\eta)=f_*\eta$. Thus $(\id_D-if)_*\eta=0$, and the same
exact sequence with target $D$ gives
\begin{equation}\label{eq:factor}
 \id_D-if=gj\qquad\text{for some }g:I\to D.
\end{equation}

If $M$ fails the chain condition, choose $P_j$ as in
Theorem~\ref{thm:mono}. Direct sums of copies of $I$ are injective
by Baer's criterion, since each left ideal is finitely generated.
Hence the chain stabilizes on $I$. Passing to a tail and reindexing,
we have $P_0(I)=P_N(I)$ for all $N$. Form $x,x_N$ for this tail
as before. Because $x\in P_0(D)$, the element $j(x)$ belongs to
every $P_N(I)$. By \eqref{eq:factor}, $x-if(x)$ belongs to every
$P_N(D)$. Subtraction from $x-i(x_N)\in P_N(D)$ and purity now give
$f(x)-x_N\in P_N(C)$, the impossible solution of \eqref{eq:pp}.
Thus a natural section implies injectivity, proving the result.
\end{proof}

For abelian groups and infinite $B$, the degree-one comparison is
an isomorphism for every source precisely when $M$ is the direct sum
of a divisible and a finite group. Indeed, by Theorem~\ref{thm:mono}
the chain $j!M$ must stabilize, say at $k!M$. This subgroup is
divisible, since for each $n$ one can choose $j\ge k$ with $nk!$
dividing $j!$. The quotient is finite by Theorem~\ref{thm:cyclic}.
Conversely the divisible summand gives zero on both sides, and the
finite summand has identical coefficient groups.

\Needspace{7\baselineskip}
\section{Boolean localization and distributivity}\label{sec:dist}

A name for a single element of a ground-model module becomes constant
on a partition. A cochain may specify many such names at once. Can
we choose one partition on which every coordinate has finite range?
Can we even decide the whole tuple on each piece? The two questions
correspond to the two arrows of \eqref{eq:three}.

For a ground-model complex $X$ take a semi-free resolution $P$ as in
Theorem~\ref{thm:derived}. For a discrete complex $M$ the maps on $b$
are induced by
\begin{equation}\label{eq:chainthree}
 C_{B\rest b}\big(\Hom^\bullet(P,M)\big)
 \longrightarrow \Hom^\bullet(P,C_{B\rest b}(M))
 \longrightarrow \Hom^\bullet(P,D_{B\rest b}(M)).
\end{equation}
The first arrow sends a finite-range family of whole maps to its
coordinate families. By exactness of $C$ it induces $\alpha^n$ on
cohomology. Evaluation at each point recovers the corresponding
value of the original class, so $\alpha^n$ is injective. The second
arrow induces $\theta^n$.

Write $\alpha^{n,\loc}$ and $\theta^{n,\loc}$ for the maps of Boolean
sheaves obtained by applying $a$ to cohomology. By exactness we may
equally apply $a$ before taking cohomology. The left term becomes the
sheaf of names for elements of the checked ground-model cohomology
group. The right term is already a Boolean sheaf, both degreewise by
\eqref{eq:coordinates} and on cohomology by \eqref{eq:exactdesc}.
By \eqref{eq:parts}, the local kernel of $\theta^n$ vanishes exactly
when each kernel class on each $S_b$ restricts to zero on some
partition of $b$.

\subsection{Finite choices in each coordinate}

For infinite ground-model cardinals $\kappa,\lambda$, write
$\WD(\kappa,\lambda)$ for weak $(\kappa,\lambda)$-distributivity of $B$
\cite[Definition~14.23]{Kopp}. This is the law
\begin{equation}\label{eq:law}
 \bigwedge_i\bigvee_j b_{i,j}
 =
 \bigvee_{F\in([\lambda]^{<\omega})^\kappa}
           \bigwedge_i\bigvee_{j\in F(i)} b_{i,j}
\end{equation}
for all arrays in $B$ indexed by $i<\kappa$, $j<\lambda$. Applying
the law to partitions of possible values shows that every family of
$\kappa$ names in $\ck\lambda$ admits a Boolean cover on each piece of
which all coordinates have finite range. The finite sets may depend
on the piece and on the coordinate. Conversely, below the left side
of \eqref{eq:law}, refine each row to a partition and mix its labels.
Applying this assertion to the resulting names gives the law. In
particular, the law passes to each $B\rest b$.

For $\kappa=\lambda=\omega$ this is $\omega^\omega$-bounding.
It says that $1_B$ forces every function $\omega\to\omega$ to be
eventually dominated by some ground-model function. Finite sets of
values give pointwise bounds on each piece. Conversely one may decide
the ground bound, the cutoff and the finitely many initial values on
a cover. Requiring a single ground bound on $1_B$ for a given name
can be stronger. Write $\mathfrak b$ for the least cardinality in $V$
of a family in $\omega^\omega$ unbounded under eventual domination.

\begin{theorem}[Two comparisons]\label{thm:dist}
Allow all pairs $(X,M)$ over small preadditive categories for which
$X$ has a semi-free resolution with at most $\kappa$ generators
altogether and each $M^j(t)$ is discrete of size at most $\lambda$.
\begin{enumerate}
\item The maps $\alpha^{n,\loc}$ are isomorphisms for every such pair
and every $n$ if and only if $B$ adds no subsets of $\kappa$. It
suffices to test $\alpha^{1,\loc}$ over $\Z$ with
$A=(\Z/2)^{(\kappa)}$ and $M=\Z$.
\item The maps $\theta^{n,\loc}$ are isomorphisms throughout this
range if and only if $B$ satisfies $\WD(\kappa,\lambda)$. It suffices
to test surjectivity of $\theta^{1,\loc}$ over $\Z$ with
$A=(\Z/2)^{(\kappa)}$ and $M=\F_2^{(\lambda)}$.
\item Both comparisons are isomorphisms throughout this range precisely
when every function $\ck\kappa\to\ck\lambda$ in the extension belongs
to the checked set of ground-model functions.
\end{enumerate}
\end{theorem}

\begin{proof}
In a fixed degree of the middle complex of \eqref{eq:chainthree},
list in $V$ the finitely many possible values of each entry. The
choice of an index in every list is coded by a subset of
$\kappa\times\omega$. If $B$ adds no subsets of $\kappa$, a partition
decides this code, hence the entire tuple, on each piece. This proves
local surjectivity for the first arrow degreewise. For the second,
embed each coordinate set in $\lambda$. Law~\eqref{eq:law} gives one
cover making every entry of a tuple on the right finite-range on each
piece. Both arrows are termwise injective, proving sufficiency in
(i) and (ii).

For necessity take the resolution of $(\Z/2)^{(\kappa)}$ by multiplication
by $2$ on $\Z^{(\kappa)}$. It gives
$\Ext^1_\Z(A,N)\simeq(N/2N)^\kappa$. For $M=\Z$ the middle and right
groups on $b$ both consist of all $\kappa$-tuples of binary names below
$b$. The localized image from the left consists precisely of names
for old binary tuples, proving the first test. For
$M=\F_2^{(\lambda)}$ the second arrow on cohomology is
\[
       C_{B\rest b}(M)^\kappa\longrightarrow D_{B\rest b}(M)^\kappa.
\]
A ground-model bijection $M\simeq\lambda$ identifies its local
surjectivity with \eqref{eq:law}.

Finally, finite sets of possible values on a piece let us encode the
remaining choices by one binary subset as above. Thus (i) and (ii)
together preclude new functions. Conversely, if every function is
old, a partition decides it piecewise, giving both conditions.
\end{proof}

\subsection{A test with integer coefficients}

For $M=\Z$ the map $\theta^1$ is already onto. The same distributive
law now appears as a criterion for injectivity.

\begin{theorem}[An integral kernel test]\label{thm:qtest}
For each infinite $\kappa$ the following are equivalent.
\begin{enumerate}
\item $B$ satisfies $\WD(\kappa,\omega)$.
\item $\theta^{1,\loc}_{A,\Z}$ is an isomorphism for every abelian
group $A$ of cardinality at most $\kappa$.
\item $\theta^{1,\loc}_{\Q^{(\kappa)},\Z}$ is injective.
\end{enumerate}
\end{theorem}

\begin{proof}
Every group in (ii) has a free resolution on at most $\kappa$
generators in total, so Theorem~\ref{thm:dist} gives (i)$\Rightarrow$(ii).
Clearly (ii) implies (iii). For the converse, the computation for
$\Q$ in Theorem~\ref{thm:integral} gives, compatibly with restriction,
\begin{equation}\label{eq:Qkernel}
 \ker\theta^1_{\Q^{(\kappa)},\Z}(B\rest b)
       \simeq U_{B\rest b}(\Z)^\kappa .
\end{equation}
A tuple of integer names represents zero on $S_c$, $c\le b$, precisely
when each coordinate has finite range there. Local vanishing for all
tuples is therefore \eqref{eq:law} with $\lambda=\omega$.
\end{proof}

Each copy of $U_B(\Z)$ dies upon sheafification. For a countable
product the Cohen algebra already gives a different answer. Present
Cohen forcing by $\omega^{<\omega}$ and take the coordinates of its
generic sequence in \eqref{eq:Qkernel}. Below any finite condition a
fresh coordinate can assume every natural number. Thus this kernel
class is nonzero on every nonempty clopen. Random forcing, by contrast,
passes the countable integral test but adds a binary real and so fails
the first test of Theorem~\ref{thm:dist}. The measure estimate is
given in Example~\ref{ex:ring-random}.

\begin{corollary}\label{cor:atomic}
The maps $\theta^{1,\loc}_{A,\Z}$ are isomorphisms for all $A$ if and
only if $B$ is atomic.
\end{corollary}

\begin{proof}
Atoms give a cover deciding all names for ground-model elements.
If there is a nonzero atomless part, for each nonzero $b$ in it choose
an integer name taking infinitely many values on $b$, by partitioning
$b$ into countably many nonzero pieces. Extend it by zero elsewhere.
No nonzero condition in that part makes all these names finite-range,
so $\WD(|B|,\omega)$ fails.
\end{proof}

\subsection{Group cohomology and cofiltered limits}

For the free group $F_\kappa$ and any trivial module $N$ we have
$H^1(F_\kappa,N)=N^\kappa$. Thus for trivial discrete coefficients
$M$ of size $\lambda$ the local surjectivity test for $H^1$ is exactly
$\WD(\kappa,\lambda)$. To put the same test in degree $n\ge1$, use
$F_\kappa\times\Z^{n-1}$. Tensor the resolution from the Cayley tree
of $F_\kappa$ over $\Z$ with the length-one resolutions of the cyclic
factors. The augmented resolutions split over $\Z$, so this resolves
the trivial module. All cochain differentials vanish for trivial
coefficients and the top term is again $N^\kappa$.

A cofiltered diagram can detect the same law by injectivity. The
construction makes the possible values of a name appear as the
support of one row in a quotient by a direct sum.

\begin{proposition}\label{prop:cofiltered}
For $\omega\le\lambda\le\kappa$ the following are equivalent.
\begin{enumerate}
\item $B$ satisfies $\WD(\kappa,\lambda)$.
\item In every degree the local comparison of derived limits is an
isomorphism for diagrams of abelian groups of size at most $\lambda$
over categories with at most $\kappa$ arrows.
\item The degree-one local comparison is injective for the diagram
\[
 W_{F,E}=\bigoplus_{j\in F}\Z^{(\lambda\setminus E)},\qquad
 F\in[\kappa]^{<\omega},\quad E\in[\lambda]^{<\omega}.
\]
Arrows go from larger pairs to smaller pairs by forgetting summands
and including the remaining tails.
\end{enumerate}
\end{proposition}

\begin{proof}
The bar resolution in \eqref{eq:limcompare} uses at most $\kappa$
generators, giving (i)$\Rightarrow$(ii) by Theorem~\ref{thm:dist}.
The displayed diagram satisfies the size bounds, giving (iii).

For (iii)$\Rightarrow$(i) put $Y_E=\Z^{(\lambda\setminus E)}$.
For each $j<\kappa$ define $R_jY$ at $(F,E)$ to be $Y_E$ if
$j\in F$ and zero otherwise. This exact functor of $E$-diagrams is
right adjoint to restriction along $E\mapsto(\{j\},E)$. Indeed, a
map to $R_jY$ is determined at each nonzero component by its value
after restriction along $(F,E)\to(\{j\},E)$. Thus $R_j$ preserves
injectives and $\lim R_jY=\lim Y$. Since $W=\prod_{j<\kappa}R_jY$,
exactness of products and closure of injectives under products give
$\lim^1 W=\prod_{j<\kappa}\lim^1 Y$. This reduction works also after
$C_B$ or $D_B$, since each object sees only finitely many factors.

The sequence $0\to Y_E\to\Z^{(\lambda)}\to\Z^E\to0$ gives
$\lim^1Y=\Z^\lambda/\Z^{(\lambda)}$. Indeed the limit of the last
diagram is $\Z^\lambda$ and the constant middle diagram is acyclic
for the limit, since the nerve contracts at the terminal object
$\varnothing$. After applying $C_B$ we obtain instead
\[
 \lim\nolimits^1 C_B Y=C_B(\Z)^\lambda/C_B(\Z)^{(\lambda)},
\]
since a finite-range family in a direct sum has a common finite
support. In the Boolean universe the original calculation applies
with checked indices, since the finite subsets of a checked set
remain the same.

Given names $\dot f(j)$ in $\ck\lambda$, represent the $j$th class
by the row
\[
 \left(\mathbf 1_{S_{\bv{\dot f(j)=\ck\alpha}}}\right)_{\alpha<\lambda}.
\]
By \eqref{eq:limcompare} the comparison sends each row to the
corresponding named tuple. It is forced to have singleton support,
so the family lies in the kernel. Over $S_b$ its class on the
condensed side vanishes exactly when every row has finite support
there, equivalently when every $\dot f(j)$ has finite range there.
Applying (iii) to this family gives a partition as in \eqref{eq:law}.
\end{proof}

\section{Which sources have zero kernel?}\label{sec:source}

A single integer name becomes constant on a Boolean cover. For a
family of names the difficulty is to choose the \emph{same} cover.
A finite rational basis allows us to do so. A free summand requires
no cover at all. These two observations account for the two summands
in the following theorem.

\begin{theorem}\label{thm:source}
Let $A$ be an abelian group and put $A_{\mathrm{tf}}=A/A_{\mathrm{tor}}$.
\begin{enumerate}
\item The map $\theta^1_{A,\Z}$ is injective for every complete Boolean
algebra $B$ if and only if $A_{\mathrm{tf}}$ is free.
It suffices to test $\mathcal P(I)$ for any one infinite set $I$ with
$2^{|I|}\ge |A_{\mathrm{tf}}|$.
\item The map $\theta^{1,\loc}_{A,\Z}$ is injective for every complete
Boolean algebra $B$ if and only if $A_{\mathrm{tf}}$ is a direct sum
of a finite-rank group and a free group. Choose a basis $X$ of
$A_{\mathrm{tf}}\otimes\Q$ contained in $A_{\mathrm{tf}}$. It suffices
to test the Boolean completion of the forcing of finite partial
functions from $X$ to $\Q$, ordered by extension.
\end{enumerate}
\end{theorem}

Write $T=A_{\mathrm{tf}}$. Both $D_B(\Z)$ and $U_B(\Z)$ are
torsion-free, so the two Hom groups computing the kernel in
\eqref{eq:kerZ} are unchanged when we replace $A$ by $T$. This
identification respects restriction. It therefore computes the
local kernel as well. We use the notation
\[
 \mathcal K_b(T)=\ker\theta^1_{T,\Z}(B\rest b),\qquad
 \mathcal K^{\loc}_B(T)=\ker\theta^{1,\loc}_{T,\Z}.
\]
The latter is the sheaf associated to $b\mapsto\mathcal K_b(T)$.

Here is a way to produce classes in $\mathcal K_1(T)$. Given a name
$\dot q$ for a homomorphism from $\ck T$ to the rationals, put
\[
 f_{\dot q}(t)=[\lfloor\dot q(t)\rfloor]\in U_B(\Z).
\]
We suppress checks on arguments of names. The error in adding two
floors is either $0$ or $-1$, so $f_{\dot q}$ is additive. Denote its
connecting class in \eqref{eq:kerZ} by $\xi_{\dot q}$. For $c>0$,
\begin{equation}\label{eq:char-bound}
 \xi_{\dot q}|_c=0
 \quad\Longleftrightarrow\quad
 \exists d\in\omega^T\ \exists\dot h\quad
 c\Vdash |\dot q(t)-\dot h(t)|\le d_t\quad(t\in T),
\end{equation}
where $\dot h$ names a homomorphism $\ck T\to\ck\Z$ on $c$, and $d$
belongs to the ground model. Indeed, a lift of $f_{\dot q}|_c$ to
$D_{B\rest c}(\Z)$ is exactly such an integer character. Its difference
from the floor has finite range at each $t$, which is equivalent to
the displayed bounds.

\subsection{Compact families of lifts}

Give each group of characters the topology of pointwise convergence
and write $\mathbb T=\R/\Z$. A family in $\Hom(T,\R)$ has compact
closure if and only if it is bounded at each $t\in T$. For sufficiency
use the product of the corresponding compact intervals and the
closedness of the additivity equations.

\begin{lemma}\label{lem:compact-lifts}
A torsion-free group $T$ is free if and only if reduction modulo $\Z$
maps some compact subset of $\Hom(T,\R)$ onto $\Hom(T,\mathbb T)$.
\end{lemma}

\begin{proof}
For a free group, prescribe values in $[0,1]$ on a basis. For the
converse, let $I$ be infinite and write $\ell^\infty(I,L)$ for the
bounded functions from $I$ to $L$, where $L=\Z$ or $\R$. The sequence
\begin{equation}\label{eq:bounded-characters}
 0\longrightarrow\ell^\infty(I,\Z)
 \longrightarrow\ell^\infty(I,\R)
 \longrightarrow\mathbb T^I\longrightarrow0
\end{equation}
is exact by the choice of representatives in $[0,1)$, and its middle
term is divisible. Lift every coordinate of a map $T\to\mathbb T^I$
into the given compact set. Pointwise boundedness puts the resulting
map in $\Hom(T,\ell^\infty(I,\R))$. Consequently
$\Ext^1(T,\ell^\infty(I,\Z))=0$.

By N\"obeling's theorem \cite[Satz~1]{Noe}, the group
$\ell^\infty(I,\Z)=C(\beta I,\Z)$ is free of rank $2^{|I|}$.
Here $\beta I=S(\mathcal P(I))$ has $2^{|I|}$ clopens. Choose
$2^{|I|}\ge |T|$. In the free presentation on the elements of $T$
the kernel is free of rank at most $2^{|I|}$, hence isomorphic to
a direct summand of $\ell^\infty(I,\Z)$. The presentation splits,
and $T$ is free.
\end{proof}

\subsection{A class whose values exhaust ordinary Ext}

Let $X\subseteq T$ be a rational basis, meaning a basis of
$T\otimes\Q$. Restriction to $X$ gives a homeomorphism
$\Hom(T,\R)\simeq\R^X$, since every $t\in T$ is a finite rational
linear combination of basis elements. For $I$ as in
Theorem~\ref{thm:source}(i), there is a dense family $(q_i)_{i\in I}$
consisting of rational characters. Indeed, embed $X$ in $\{0,1\}^I$
and restrict the rational-valued functions depending on finitely
many coordinates to $X$. There are at most $|I|$ such functions,
and a finite set of points can be separated by finitely many
coordinates.

Their reductions are dense in $\Hom(T,\mathbb T)$. To match a circle
character on a finite set, lift it to $\R$ on the free subgroup
generated by that set and extend the lift to $T$ by divisibility.
Approximating the extension on the finite set proves density.

For $B=\mathcal P(I)$, the $q_i$ together give a name $\dot q$.
In this case $D_B(\Z)=\Z^I$ and $C_B(\Z)=\ell^\infty(I,\Z)$.
Evaluation at $s\in\beta I$ acts on extension classes by pushing out
along $C_B(\Z)\to\Z$.

\begin{proposition}\label{prop:universal-class}
The class $\xi=\xi_{\dot q}\in\mathcal K_1(T)$ satisfies
\[
             \{\xi(s):s\in\beta I\}=\Ext^1(T,\Z).
\]
It vanishes if and only if $T$ is free.
\end{proposition}

\begin{proof}
Put $d_i(t)=\lfloor q_i(t)\rfloor$ and take the ultrafilter limit
\[
 v_s(t)=\lim_{i\to s}\big(q_i(t)-d_i(t)\big)\in[0,1].
\]
The reduction $\chi_s$ of $v_s$ is a character. It is the limit of
$q_i\bmod\Z$, and these limits exhaust $\Hom(T,\mathbb T)$ by
compactness and density. The cocycle of the pullback defining $\xi$
has $i$th coordinate $d_i(t)+d_i(u)-d_i(t+u)$. Its value at $s$ is
\[
                 -v_s(t)-v_s(u)+v_s(t+u).
\]
Thus $\xi(s)=-\partial\chi_s$, where $\partial$ is the connecting map
for $0\to\Z\to\R\to\mathbb T\to0$. This map is onto since $\R$ is
divisible.

If $\xi=0$, \eqref{eq:char-bound} supplies integer characters $h_i$
such that the $q_i-h_i$ are pointwise bounded. Their compact closure
maps onto the circle character group, since its image contains the
dense family of reductions. Lemma~\ref{lem:compact-lifts} gives
freeness. Conversely, freeness makes $\cE_B^1(T,\Z)$ zero.
\end{proof}

This proves Theorem~\ref{thm:source}(i). In particular, for a nonfree
Whitehead group this one class is nonzero and every point evaluation
is zero.

There is a useful variant. If $(b_i)_{i\in I}$ is a partition of
unity in $B$ into nonzero pieces, mix the $q_i$ on these pieces.
The resulting class is the image of $\xi$ under the coefficient map
$\ell^\infty(I,\Z)\to C_B(\Z)$ given by the same mixing. This follows
by mixing the entire coefficient sequence \eqref{eq:sescoef}.
Evaluation at a chosen point of each $S_{b_i}$ gives a retraction
on the bounded functions, so the map on Ext is injective.
Every infinite complete $B$ admits a countably infinite partition.
For such $B$ and $|T|\le 2^{\aleph_0}$, the global kernel is therefore
zero exactly when $T$ is free.

\subsection{What a finite condition can decide}

\begin{proof}[Proof of Theorem~\ref{thm:source}(ii)]
Suppose $T=H\oplus F$ with $H$ of finite rank and $F$ free. Only
$H$ contributes to the kernel. For a map $H\to U_B(\Z)$ take
representative names on a finite rational basis. A partition
deciding all these names makes their images zero, hence kills the
map by unique divisibility. This works on every relative algebra.

For the converse let $\dot q$ be the rational character obtained by
linear extension of the generic assignment $X\to\Q$ in the stated
forcing. Local injectivity implies that $\xi_{\dot q}$ vanishes
on some basic condition $p$. Write $E=\operatorname{dom}p$ and
choose $d$ and $\dot h$ as in \eqref{eq:char-bound} on $p$.

The same bounds work for \emph{every} ground-model assignment
$r:X\to\Q$ extending $p$. To see this, also denote its rational
extension by $r$. Choose a Stone ultrafilter containing all the
conditions $r|_J$ for finite $J\supseteq E$. At each $t\in T$
some such condition fixes $\dot q(t)=r(t)$, so $\dot h(t)$ has
only finitely many possible values there. The ultrafilter selects
one of them, say $h_r(t)$. Intersect the deciding conditions for
$t,u,t+u$ to see that $h_r$ is additive. We have obtained
\[
           h_r\in\Hom(T,\Z),\qquad |r(t)-h_r(t)|\le d_t
           \quad(t\in T).
\]

Put $H=T\cap\operatorname{span}_{\Q}E$. The restrictions
$\sigma_r=h_r|_H$ form a finite set, since their values on $E$
determine them and lie in fixed finite intervals about $p(x)$.
Choose one $h^\sigma$ realizing each restriction and fix an
assignment $r_0$ extending $p$. Now the characters
\[
                    (r-r_0)-(h_r-h^{\sigma_r})
\]
vanish on $H$ and are pointwise bounded. On the torsion-free quotient
$T/H$ they reduce to a dense family of circle characters. Indeed,
$r-r_0$ ranges over all rational assignments on the basis given by
$X\setminus E$. Their real lifts have compact closure, so
Lemma~\ref{lem:compact-lifts} makes $T/H$ free. The quotient map
splits, and $H$ has finite rank.
\end{proof}

\subsection{Countable groups and a fixed algebra}

For a countable source the obstruction can be read from one function
$\omega\to\omega$. We shall encode its successive values at elements
on which every integer character vanishes.

\begin{lemma}\label{lem:invisible}
Let $H$ be pure in a torsion-free group $K$ of finite rank.
If $K/H$ is nonfree, some $t\in K\setminus H$ is killed by all
homomorphisms $K\to\Z$, even after forcing.
\end{lemma}
\begin{proof}
Restriction to a finite rational basis embeds $\Hom(K,\Z)$ in
$\Z^m$ for some finite $m$. Choose generators of this dual and let
$D$ be their common kernel. Then $K/D$ embeds in a finitely generated
free group. If $D\subseteq H$, the group $K/H$ would be finitely
generated and torsion-free, hence free. Take $t\in D\setminus H$.
A homomorphism after forcing is still determined by a finite tuple
of integers. Its rational extension takes integer values on $K$
exactly when the same tuple does so in the ground model.
\end{proof}

\begin{theorem}\label{thm:countable}
For a countable abelian group $A$ and a complete Boolean algebra $B$,
the map $\theta^{1,\loc}_{A,\Z}$ is injective if and only if at least
one of the following holds.
\begin{enumerate}
\item $B$ satisfies $\WD(\omega,\omega)$.
\item $A_{\mathrm{tf}}$ is a direct sum of a free group and a group of
finite rank.
\end{enumerate}
\end{theorem}

\begin{proof}
Theorem~\ref{thm:qtest} gives sufficiency in (i) and
Theorem~\ref{thm:source} gives it in (ii). Suppose both fail.
Below some $b>0$ there is a name $\dot f$ for a function
$\omega\to\omega$ with no pointwise ground-model bound on any
nonzero $c\le b$.

Exhaust $T=A_{\mathrm{tf}}$ by pure finite-rank subgroups
$0=H_0\subset H_1\subset\cdots$ with every $H_{n+1}/H_n$ nonfree.
Indeed, $T/H_n$ is torsion-free and cannot be free, since a splitting
would give (ii). Exhaust this quotient by intersections with the
rational spans of finite initial segments of an enumeration. If
each intersection were free, it would be finitely generated.
Successive quotients would then be finitely generated and torsion-free
by purity. The inclusions would split and the union would be free.
Take a nonfree stage large enough to contain the image of the next
element of a fixed enumeration of $T$, and take its preimage for
$H_{n+1}$.

Choose $t_n\in H_{n+1}\setminus H_n$ by Lemma~\ref{lem:invisible}.
Purity gives a rational character $q_n$ on $T$ vanishing on $H_n$
with $q_n(t_n)=1$. Form the name
\[
                  \dot q=\sum_{n<\omega}\dot f(n)q_n .
\]
At each element only finitely many terms contribute. Were
$\xi_{\dot q}$ zero on some $0<c\le b$, take $d,\dot h$ from
\eqref{eq:char-bound}. On $c$ we have $\dot h(t_n)=0$ for every $n$.
Evaluating the bound at $t_n$ gives
\[
       \left|\dot f(n)+\sum_{j<n}\dot f(j)q_j(t_n)\right|
         \le d_{t_n}.
\]
Starting at $n=0$, define
$g(n)=\lceil d_{t_n}+\sum_{j<n} g(j)|q_j(t_n)|\rceil$ in the
ground model. Induction gives $c\Vdash\dot f(n)\le g(n)$ for all $n$,
a contradiction. Thus the class survives every Boolean cover of $b$.
\end{proof}

\section{The Boolean support of an extension class}\label{sec:fixed}

Fix $B$ and a torsion-free group $T$ of arbitrary rank. The bound
in \eqref{eq:char-bound} involves a character defined on all of $T$.
We now eliminate that character from the test. What remains is a
family of integer lattices in finite dimensions and a single bound
for each basis element. Varying the bounds will give the precise
Boolean value of local vanishing.

\subsection{Integral characters on finite-rank subgroups}

Choose a rational basis $X\subseteq T$ and identify
$\Z^{(X)}\subseteq T\subseteq\Q^{(X)}$. For finite $E\subseteq X$ set
\begin{equation}\label{eq:lattices}
 T_E=T\cap\Q^E,\qquad
 \Lambda_E=\{w\in\Z^E:\langle w,t\rangle\in\Z
                              \text{ for every }t\in T_E\}.
\end{equation}
Here $\Q^E$ denotes the vectors supported on $E$. Thus $T_E$ is
pure of finite rank and $\Lambda_E$ is the image of $\Hom(T_E,\Z)$
on $E$. The lattice is finitely generated and may have rank less
than $|E|$. Its members need only define characters on $T_E$.

An integer name $d_x$ for each $x\in X$ gives an array
$a_{x,k}=\bv{d_x=k}$, $k\in\Z$. Conversely, take any array in $B$
whose entries in each row are pairwise disjoint and have join one.
Zero entries are allowed.
Write
\[
 [v]_a=\bigwedge_{x\in E}a_{x,v_x}\quad(v\in\Z^E),\qquad
 J_E(g)=\prod_{x\in E}([-g_x,g_x]\cap\Z)\quad(g\in\omega^X).
\]
The values of the $d_x$ modulo $C_B(\Z)$ extend uniquely to a
homomorphism $T\to U_B(\Z)$ by unique divisibility. Call the
corresponding class in $\mathcal K_1(T)$ $\xi_a$. Every class arises
in this way by choosing representatives on $X$. Define
\begin{equation}\label{eq:lawT}
 L_T(a)=
 \bigvee_{g\in\omega^X}
 \ \bigwedge_{E\in[X]^{<\omega}}
 \ \bigvee_{v\in\Lambda_E+J_E(g)}[v]_a .
\end{equation}
The joins and meets use ground-model indexing sets throughout.
The \emph{support} of a section of a Boolean sheaf is the complement
of the largest element on which it vanishes. This largest element
exists by the sheaf axiom.

\begin{theorem}[The finite-tuple criterion]\label{thm:fixedB}
For $c>0$, the restriction $\xi_a|_c$ is zero if and only if there
is a single $g\in\omega^X$ such that for every finite $E\subseteq X$,
\begin{equation}\label{eq:contain}
 \{v\in\Z^E:c\wedge[v]_a>0\}\subseteq\Lambda_E+J_E(g).
\end{equation}
The support of the image of $\xi_a$ in the local kernel is
$\neg L_T(a)$. In particular the following are equivalent.
\begin{enumerate}
\item $\mathcal K^{\loc}_B(T)=0$.
\item $L_T(a)=1$ for every array $a$.
\item For every $a$ and $b>0$, there are $0<c\le b$ and $g\in\omega^X$
satisfying \eqref{eq:contain} for all finite $E$.
\end{enumerate}
\end{theorem}

\begin{proof}
If $\xi_a|_c=0$, \eqref{eq:kerZ} supplies an integer character name
$h$ such that each $d_x-h(x)$ has finite range on $c$. Choose $g_x$
bounding its absolute value there. On a nonzero part of
$c\wedge[v]_a$, decide $h(x)$ for all $x\in E$. The resulting tuple
$w$ belongs to $\Lambda_E$, since clearing denominators in each
$t\in T_E$ shows that $\langle w,t\rangle$ is integral. This gives
$v-w\in J_E(g)$.

Conversely, \eqref{eq:contain} provides a correction on every finite
$E$. We need corrections that agree on overlaps. Work in the forcing
extension below $c$ with the tuple $d=(d_x)_{x\in X}$. In the compact
product of the finite discrete intervals $[-g_x,g_x]\cap\Z$, impose on
$u$ the conditions
\begin{equation}\label{eq:fip}
                 d|_E-u|_E\in\Lambda_E
                    \qquad(E\in[X]^{<\omega}).
\end{equation}
These closed sets have the finite intersection property. For finitely
many conditions take the union $E$ of their index sets. The tuple
$d|_E$ must belong to $\Lambda_E+J_E(g)$ by \eqref{eq:contain},
since finite subsets and finite tuples of integers are absolute.
A solution on $E$ works on each smaller set by restriction of
characters. Compactness gives a simultaneous $u$. The product here
is formed in the extension, so $u$ may be new.

Extend $d-u$ rationally from $X$. It is integral on every $T_E$
by \eqref{eq:fip}, hence on $T$. The maximum principle supplies a
name for this integer character. It lifts the prescribed map to
$U_{B\rest c}(\Z)$, since their values agree modulo finite-range
names on $X$. This proves the claim about $\xi_a|_c$.

For fixed $g$, the meet in \eqref{eq:lawT} is the largest $c$
satisfying \eqref{eq:contain}, as the $[v]_a$ partition unity for each
$E$. Disjoint refinement shows that the join over $g$ is the largest
element on which the sheafified class vanishes. Its complement is
the support. Each class on $b$ extends by zero to the complement,
so testing global classes suffices. Finally, a join is one precisely
when every positive element meets some term of the join. This gives
(iii) and completes the proof.
\end{proof}

The support calculation makes independence of the chosen basis
explicit. For fixed $E,v,g$, failure of $v\in\Lambda_E+J_E(g)$
even has a finite witness. Each $t=r/m\in T_E$, with $r\in\Z^E$
and $m>0$, imposes the congruence
$\langle r,v-u\rangle\equiv0\pmod m$ on the correction $u$.
If no correction works, select one violated congruence for each
$u$ in the finite box $J_E(g)$. This argument applies even when
$T_E$ is infinitely generated. One may take cofinal families of
finite sets under inclusion and of bounds under pointwise order in
\eqref{eq:lawT}. Indeed, a correction restricts to every smaller set
and remains valid for every larger bound. The same bound must work
on all finite sets.

\begin{example}\label{ex:diagonal}
Fix a prime $p$, an infinite set $I$, and independent vectors $x_*$
and $x_i$ for $i\in I$. Set
\[
 T=\Z x_* \oplus \bigoplus_{i\in I}\Z[1/p](x_i-x_*),\qquad
 X=\{x_*\}\cup\{x_i:i\in I\}.
\]
Every coordinate axis meets $T$ in the cyclic group on its basis
vector. Yet $\Lambda_E$ consists of constant vectors for each
nonempty finite $E$. Indeed, every difference of two basis elements
of $E$ is divisible in $T_E$ by every power of $p$. Conversely the
sum of the coordinates of any element of $T$ is integral.

By the test on pairs, $\xi_a|_c=0$ implies that every
$d_{x_i}-d_{x_*}$ has finite range on $c$. These bounds suffice,
since subtracting the common value $d_{x_*}$ leaves just the indicated
differences. Taking $d_{x_*}=0$ allows arbitrary integer names in them.
Thus $\mathcal K^{\loc}_B(T)=0$ is equivalent to $\WD(|I|,\omega)$,
although the one-coordinate lattices agree with those of a free group.
\end{example}

For $\Q^{(X)}$ the lattices are zero, recovering
Theorem~\ref{thm:qtest} when $X$ is infinite. For $\Z^{(X)}$ we
can take $g=0$. If $T$ is $\aleph_1$-free, meaning that every
countable subgroup is free, each $T_E$ is free of finite rank.
Then $\Lambda_E$ has finite index in $\Z^E$ by clearing denominators
in a finite generating set of $T_E$. Each individual $E$ therefore
admits a bound valid for all tuples. Section~\ref{sec:mathias} gives
an example where these bounds cannot be chosen simultaneously.

\subsection{Reconstruction from a closed subgroup}

The congruences in the proof suggest completing each coordinate.
Put $P_X=\widehat{\Z}^{\,X}$, where
$\widehat{\Z}=\varprojlim_m\Z/m\Z$ with $m$ ordered by divisibility.
For $g\in\omega^X$ view the box $J_X(g)=\prod_{x\in X}
([-g_x,g_x]\cap\Z)$ as a compact subset of $P_X$. Pair $P_X$ with
$(\Q/\Z)^{(X)}$ by
\[
 \left\langle z,\frac{r}{m}+\Z^{(X)}\right\rangle
          =\frac1m\sum_x r_x(z_x\bmod m)\pmod{\Z}
             \qquad(r\in\Z^{(X)},\ m>0).
\]
Compatibility of residues under divisibility makes the pairing
independent of representatives. Define the closed annihilator and
its quotient map by
\[
 H_T=(T/\Z^{(X)})^\perp,\qquad
 \rho_T:P_X\longrightarrow P_X/H_T .
\]

The data needed from $B$ can also be specified once for all ranks.
Let $\mathcal I_B$ be the group of continuous maps $S\to\widehat{\Z}$
which are locally constant with integer values on some dense open set
depending on the map. Form the compact sets
\[
 Q_b=\{(u(s))_{u\in\mathcal I_B}:s\in S_b\}
                        \subseteq\widehat{\Z}^{\,\mathcal I_B}.
\]
Clopen indicators separate points, so this evaluation embeds $S$.
A map $\sigma:X\to\mathcal I_B$ induces the coordinate map
$\sigma^*:(z_u)_u\mapsto(z_{\sigma(x)})_x$.

\begin{theorem}[Parametrization]\label{thm:profinite}
Take the closed subgroups $H\le P_X$ satisfying
\begin{equation}\label{eq:boxes}
 \forall\sigma:X\to\mathcal I_B\quad\forall b>0\quad
 \exists\,0<c\le b\quad\exists g\in\omega^X\quad
                       \sigma^*Q_c\subseteq H+J_X(g).
\end{equation}
Up to isomorphism the torsion-free groups of rank $|X|$ with zero
local kernel are exactly the groups
\begin{equation}\label{eq:construct}
 T(H)=\{t\in\Q^{(X)}: t+\Z^{(X)}\in H^\perp\}
\end{equation}
for these $H$. Two such groups are isomorphic precisely when a rational
linear automorphism of $\Q^{(X)}$ carries one onto the other.

For any $T$ with the chosen rational basis, postcomposition by $\rho_T$
gives an isomorphism compatible with restriction to clopens,
\begin{equation}\label{eq:quotientprof}
 \mathcal K_1(T)\simeq
       \frac{\rho_T(\mathcal I_B^X)}{\rho_T(C(S,\Z)^X)} .
\end{equation}
\end{theorem}

\begin{proof}
First identify $D_B(\Z)$ with $\mathcal I_B$. A partition labelled by
integers defines a map on a dense open union of clopens. By
Lemma~\ref{lem:compact} it extends uniquely to a continuous map
$S\to\widehat{\Z}$. Conversely take a maximal disjoint family of
clopens inside the dense open set on each of which the given map
has constant integer value. The family has join one by maximality.
Agreement on dense open sets, using common refinements, shows that
the two operations are inverse and preserve addition.

A tuple in $\mathcal I_B^X$ takes values in $H_T$ exactly when the
corresponding names on $X$ extend to an integer character on $T$
in the Boolean universe. Indeed, each $t=r/m\in T$ imposes a single
congruence on finitely many coordinates. On a dense open set of
simultaneous constancy this congruence is precisely the integrality
condition on the names. Continuity extends it to all of $S$.
Thus the kernel of postcomposition by $\rho_T$ consists of the
restrictions to $X$ of $\Hom(T,D_B(\Z))$. Quotienting also by
$C(S,\Z)^X$ gives \eqref{eq:quotientprof} by \eqref{eq:kerZ}.
The same argument applies on each clopen.

Write $u(s)=(\sigma(x)(s))_{x\in X}$. By the quotient formula the
associated class vanishes on $c$ if and only if $\rho_Tu|_{S_c}$
has a lift in $C(S_c,\Z)^X$. Such a lift has finite image at each
coordinate by compactness, so $u[S_c]\subseteq H_T+J_X(g)$ for
some $g$. Conversely, this inclusion puts the image of $\rho_Tu|_{S_c}$
in $\rho_T[J_X(g)]$. Projectivity of $S_c$ lifts the map through the
continuous surjection $J_X(g)\to\rho_T[J_X(g)]$. Each coordinate
of this lift takes values in a finite discrete set. This proves
\eqref{eq:boxes} for $H_T$ exactly when the local kernel is zero.

Finally, the double annihilator recovers any subgroup of the discrete
group and any closed subgroup of $P_X$. On the discrete side, separate
a nonzero coset by a character of the quotient into $\Q/\Z$, first
on its cyclic subgroup and then by injectivity. Every character of
$(\Q/\Z)^{(X)}$ into $\Q/\Z$ is represented by a point of $P_X$,
as one sees from the compatible values on $1/m$ in each summand.
On the compact side, a point outside a closed subgroup can be separated
from it in a finite coordinate projection modulo a common $m$.
A character of the resulting finite quotient separates its image from
the subgroup, and has the displayed pairing form. This proves the
reconstruction. The criterion for isomorphism follows by tensoring
an isomorphism with $\Q$ and, in the reverse direction, by restriction.
\end{proof}

\Needspace{7\baselineskip}
\section{Cohen and collapse algebras}\label{sec:cohen}

The finite-tuple criterion asks for one bound on each coordinate
that works on all finite sets. For the Boolean algebras considered
here, a failure of uniform bounds can be arranged to persist on
every condition, unless it is confined to finitely many coordinates.
This gives a description by direct summands.

For an infinite cardinal $\nu$ put
\[
          \mathcal W_\nu=\{G:\Ext^1(G,\Z^{(\nu)})=0\}.
\]
Equivalently, $\Ext^1(G,M)=0$ for every group $M$ of cardinality at
most $\nu$. Indeed, each such $M$ is a quotient of $\Z^{(\nu)}$ and
$\Ext^2$ vanishes over $\Z$. The same vanishing of $\Ext^2$ shows
that $\mathcal W_\nu$ is closed under subgroups.

\begin{theorem}\label{thm:collapse}
Let $\kappa$ be infinite. Suppose $|B|\le 2^\kappa$ and every nonzero
element of $B$ has a partition into $\kappa$ nonzero pieces. Then
$\mathcal K_1(T)=0$ exactly when $T\in\mathcal W_{2^\kappa}$, for
every torsion-free group $T$.

If in addition $B^+$ has an order-dense subset which is a countable
union of antichains, then
\begin{equation}\label{eq:collapse}
 \mathcal K^{\loc}_B(T)=0
 \quad\Longleftrightarrow\quad
 T\simeq H\oplus G,\quad
 \operatorname{rank}H<\omega,\quad G\in\mathcal W_{2^\kappa}.
\end{equation}
\end{theorem}

For example, take the Boolean completion of $\kappa^{<\omega}$ ordered
by end extension. The levels are antichains and their union is dense,
giving the size bound as well. Inside each positive element take a
basic cone, split it into its $\kappa$ immediate subcones, and add the
remainder to one piece. For $\kappa=\omega$ the completion is the
Cohen algebra. Indeed, coding a sequence of natural numbers by runs
of zeros terminated by ones identifies Baire space with the dense
$G_\delta$ of binary sequences having infinitely many ones.

\subsection{Supports of rational characters}

Retain the rational basis $X$ and put
\[
 N_Y=T\cap\Q^{(X\setminus Y)},\qquad G_Y=T/N_Y
                       \qquad(Y\subseteq X).
\]
A rational character is \emph{supported on $Y$} if it vanishes on
$X\setminus Y$, or equivalently if it factors through $G_Y$. Let
$\mathcal J$ consist of the sets $Y$ such that every family
$(q_i)_{i<\kappa}$ of rational characters supported on $Y$ admits
integer characters $h_i$ on $T$ with
\begin{equation}\label{eq:supplift}
             \sup_{i<\kappa}|q_i(t)-h_i(t)|<\infty
                            \qquad(t\in T).
\end{equation}
The $h_i$ may have arbitrary support. The collection $\mathcal J$ is
an ideal, possibly improper. For closure under finite unions, split
the assignments on a union into their restrictions to disjoint parts,
extend each by zero on the remaining basis elements, and add the
corrections.

To interpret this ideal in terms of Ext we shall need only countably
many approximations per circle character, even at uncountable rank.

\begin{lemma}\label{lem:approx}
On every torsion-free group $A$, each circle character is the pointwise
limit of reductions of a sequence of rational characters.
\end{lemma}

\begin{proof}
Extend $\chi:A\to\mathbb T$ to $A\otimes\Q$ by divisibility.
On a rational basis choose real representatives $a_{n,x}$ of
$\chi(x/n!)$. Choose $q_n(x)\in\Q$ within $1/(n+1)$ of $n!a_{n,x}$
and extend rationally. For each fixed $t=\sum_x r_xx$, the numbers
$n!r_x$ are all integral for sufficiently large $n$. The distance
from $q_n(t)\bmod\Z$ to $\chi(t)$ is then at most
$\sum_x|r_x|/(n+1)$.
\end{proof}

\begin{lemma}\label{lem:ideal}
Under the first two hypotheses of Theorem~\ref{thm:collapse}, the
following are equivalent for $Y\subseteq X$.
\begin{enumerate}
\item $Y\in\mathcal J$.
\item Pullback along $T\to G_Y$ gives the zero map
\[
          \Ext^1(G_Y,\Z^{(2^\kappa)})
               \longrightarrow\Ext^1(T,\Z^{(2^\kappa)}).
\]
\item Every $T\to U_B(\Z)$ vanishing on $N_Y$ represents zero
in $\mathcal K_1(T)$.
\end{enumerate}
If $X\setminus Y$ is finite, each condition is equivalent to
$G_Y\in\mathcal W_{2^\kappa}$.
\end{lemma}

\begin{proof}
Apply \eqref{eq:bounded-characters} with $I=\kappa$. Its left term is
free of rank $2^\kappa$ and the middle term is injective. By naturality
of the connecting map, (ii) says exactly that every family of $\kappa$
circle characters on $G_Y$ has pointwise bounded real lifts on $T$
after pullback. For the reductions of $q_i$, subtracting such lifts
from $q_i$ gives (i).

Conversely, approximate each circle character on $G_Y$ using
Lemma~\ref{lem:approx}. Since $\kappa\cdot\aleph_0=\kappa$, (i) gives
one pointwise bound on the corrected pullbacks of all approximations.
Their closure in $\Hom(T,\R)$ is compact. Its image under reduction
is closed and contains every approximating sequence, hence contains
each required pullback. This proves (ii).

By N\"obeling's theorem \cite[p.~46, Korollar]{Noe}, $C_B(\Z)$ is free.
It has size at most $2^\kappa$ by the bound on $|B|$, so it is
isomorphic to a summand of $\Z^{(2^\kappa)}$. Condition (ii) thus
gives zero pullback with coefficients $C_B(\Z)$ as well. The map
in (iii) factors through $G_Y$, so its connecting class is such a
pullback. This proves (iii).

To recover (i), mix the $q_i$ on a partition $(b_i)_{i<\kappa}$ of
unity into nonzero pieces. The resulting name $\dot q$ gives a map
$f_{\dot q}$ vanishing on $N_Y$. By (iii) and \eqref{eq:char-bound}
there is an integer character name $\dot h$ with a ground-model bound
$d_t$ on $|\dot q(t)-\dot h(t)|$ for each $t$. On $b_i$, the value
$q_i(t)$ is fixed, so $\dot h(t)$ has finite range there. Evaluate
at one point of $S_{b_i}$ for all $t$ to obtain an integer character
$h_i$. The bounds $d_t$ give \eqref{eq:supplift}.

Finally suppose $N_Y$ has finite rank and (ii) holds. Taking a
summand in the coefficients shows that the connecting map
\[
             \Hom(N_Y,\Z)\longrightarrow\Ext^1(G_Y,\Z)
\]
is onto. The source is finitely generated by restriction to a finite
rational basis. The target is divisible, as is seen by applying
$\Hom(-,\Z)$ to the injection given by multiplication by any positive
integer on $G_Y$ and using $\Ext^2=0$. Thus $\Ext^1(G_Y,\Z)=0$.
Every map $N_Y\to\Z^{(2^\kappa)}$ has image in a finite subsum,
since the images of a finite rational basis have finite support.
Its connecting class is therefore zero. By (ii) these classes exhaust
$\Ext^1(G_Y,\Z^{(2^\kappa)})$, proving the last assertion in one
direction. The reverse follows immediately from (ii).
\end{proof}

Taking $Y=X$ proves the global assertion of Theorem~\ref{thm:collapse}.
For a cofinite $Y\in\mathcal J$, the sequence
$0\to N_Y\to T\to G_Y\to0$ splits, since $N_Y$ is countable and
$G_Y\in\mathcal W_{2^\kappa}$. To obtain the local assertion we need
to force the existence of such a $Y$.

\Needspace{7\baselineskip}
\subsection{A sequence of supports}

\begin{lemma}\label{lem:ideal-seq}
If $\mathcal J$ contains no cofinite subset of $X$, there are sets
$Y_n\notin\mathcal J$ for $n<\omega$ such that each $x\in X$ belongs
to only finitely many $Y_n$.
\end{lemma}

\begin{proof}
If $\mathcal P(X)/\mathcal J$ is infinite, choose countably many
pairwise disjoint nonzero elements in this algebra. From each
representative subtract the finitely many earlier representatives.
The resulting disjoint sets work.

If the quotient is finite, lift its atoms to a finite partition of
$X$ by making representatives disjoint and adding the null remainder
to one of them. On each cell $Y$ the subsets outside $\mathcal J$
form an ultrafilter $\mathcal U$ on $Y$. If they were all principal,
deleting the finitely many principal points would leave a cofinite
member of $\mathcal J$. Choose a cell with $\mathcal U$ nonprincipal.
If $\mathcal U$ is countably incomplete, take decreasing members whose
intersection lies outside $\mathcal U$. Removing this intersection
from each member gives the required sequence.

It remains to exclude countable completeness. Let $\tau$ be the least
cardinality of a partition $(Z_\alpha)_{\alpha<\tau}$ of $Y$ into
$\mathcal U$-small sets. Such a partition exists by nonprincipality.
Every $E_\alpha=\bigcup_{\beta<\alpha}Z_\beta$ is small. Otherwise
the earlier cells and the small complement of $E_\alpha$ would give
a smaller partition. Thus $E_\alpha\in\mathcal J$. The image
ultrafilter $\mathcal V$ on $\tau$ is countably complete and contains
all tails.

For any family $(q_i)_{i<\kappa}$ supported on $Y$, truncate its basis
assignments to $E_\alpha$ and choose corrections by \eqref{eq:supplift}.
Denote the truncated characters minus their integer corrections by
$v_i^\alpha$. Fix $t\in T$. Countable completeness makes a common
integer bound on the $|v_i^\alpha(t)|$, uniform in $i$, constant on
a $\mathcal V$-large set of $\alpha$. For each $i$, the rational numbers
$v_i^\alpha(t)$ themselves have a constant value $v_i(t)$ on a
$\mathcal V$-large set, possibly depending on $i,t$. Finite
intersections show that the $v_i$ are additive and satisfy the common
bound. Since the support of $t$ is finite, the truncations agree with
$q_i(t)$ on a tail. Hence $q_i-v_i$ is integral. We obtain
$Y\in\mathcal J$, contradicting the choice of the cell.
\end{proof}

\subsection{A class that survives every condition}

\begin{proof}[Proof of the local assertion of Theorem~\ref{thm:collapse}]
In the decomposition \eqref{eq:collapse} the finite-rank summand has
zero local kernel by Theorem~\ref{thm:source}. The global assertion
applies to $G$ on every relative algebra, proving sufficiency.

Conversely, suppose no cofinite set belongs to $\mathcal J$. For
the sets $Y_n$ of Lemma~\ref{lem:ideal-seq}, choose families
$(q_{n,i})_{i<\kappa}$ supported on $Y_n$ for which \eqref{eq:supplift}
fails. We shall realize the $n$th family inside every member of the
$n$th antichain, at points where earlier terms have one common value
and later terms vanish.

Enlarge the given antichains to maximal antichains $\mathcal A_n$
without losing order density of their union. The set
\[
            S^*=\bigcap_{n<\omega}\bigcup_{p\in\mathcal A_n}S_p
\]
is dense in $S$ by the Baire theorem. Recursively construct names
$r_n$ for rational characters and closed nowhere dense sets $P_n$
as follows. For each $p\in\mathcal A_n$ choose $0<e_{n,p}\le p$
such that $S_{e_{n,p}}$ misses $P_j$ for $j<n$ and every $r_j$ for
$j<n$ is fixed there as a whole ground-model character. This is
possible because each earlier name was given by a partition into
ground characters. The clopens of each such partition have dense
open union and only finitely many previous stages occur.

Partition $e_{n,p}$ into nonzero $e_{n,p,i}$ for $i<\kappa$. Specify
$r_n=q_{n,i}$ on $e_{n,p,i}$ and $r_n=0$ off $\bigvee_p e_{n,p}$.
Choose $s_{n,p,i}\in S_{e_{n,p,i}}\cap S^*$ and let $P_n$ be the
closure of all points chosen at this stage. Each $S_{e_{n,p,i}}$
meets $P_n$ in just its chosen point, which is nonisolated by the
partition hypothesis on $B$. The clopen complement of the Boolean
join misses $P_n$ altogether. These clopens together have dense
union, so $P_n$ is nowhere dense.

The choice of $S^*$ ensures that for every $j>n$ the character $r_j$
vanishes on a neighborhood of each $s=s_{n,p,i}$. Indeed, $s$ lies
in $S_{p'}$ for some $p'\in\mathcal A_j$ and $S_{e_{j,p'}}$ misses
$P_n$. The neighborhood $S_{p'}\setminus S_{e_{j,p'}}$ works.
Disjointness from each of an infinite family of clopens alone would
say nothing about membership in their Boolean join.

Put $r=\sum_{n<\omega}r_n$. By the choice of supports, at each
$t\in T$ only finitely many stages contribute. If $\xi_r$ vanished
on $p\in\mathcal A_n$, take an integer character name $h$ and bounds
$d_t$ from \eqref{eq:char-bound} on $p$. On $e_{n,p}$ the earlier
terms have a fixed sum $r_*$. At each $s_{n,p,i}$ and for each $t$,
the value of $r(t)$ on a neighborhood is
$r_*(t)+q_{n,i}(t)$, since only finitely many later terms need be
excluded. Thus $h(t)$ has finite range on that neighborhood, giving
a well-defined integer $h_i(t)$ at the point. Intersecting the three
neighborhoods for each additivity equation shows that $h_i$ is a
character. Now
\[
           |q_{n,i}(t)-h_i(t)|\le d_t+|r_*(t)|
                         \qquad(i<\kappa,\ t\in T),
\]
contrary to the choice of the family. Therefore no element of the
dense union kills $\xi_r$, and its local support is one. This proves
that zero local kernel forces a cofinite member of $\mathcal J$,
giving the splitting established after Lemma~\ref{lem:ideal}.
\end{proof}

\begin{corollary}\label{cor:cohensmall}
For the Cohen algebra, let $T$ be torsion-free of nonfree rank at
most $\mathfrak c=2^{\aleph_0}$, where nonfree rank is the least rank
of a complement to a free summand. Then $\mathcal K^{\loc}_B(T)=0$
if and only if $T$ is a direct sum of a free group and a finite-rank
group.
\end{corollary}
\begin{proof}
Split off a free summand so that the remaining group has cardinality
at most $\mathfrak c$. Apply Theorem~\ref{thm:collapse} to this
remainder. Any $G\in\mathcal W_{\mathfrak c}$ of this size is free,
since a free presentation with kernel of size at most $\mathfrak c$
splits. The converse follows from Theorem~\ref{thm:source}.
\end{proof}

\section{How much does the nonfree rank determine?}\label{sec:rank}

A free summand of a torsion-free group $T$ makes no contribution to
$\mathcal K_b(T)$ on any piece $b$. This suggests measuring the size of
$T$ by its \emph{nonfree rank} \cite[Definition~2]{BS},
\[
 \lambda=\operatorname{nfrk}(T)
   =\min\{\operatorname{rank}H:T=H\oplus F,\ F\text{ free}\}.
\]
We regard $\WD(\lambda,\omega)$ as automatic for finite $\lambda$.
With this convention,
\begin{equation}\label{eq:rankbound}
 \WD(\lambda,\omega)\quad\Longrightarrow\quad
 \mathcal K^{\loc}_B(T)=0 .
\end{equation}
Indeed, take a decomposition realizing the minimum. For finite
$\lambda$ apply Theorem~\ref{thm:source} to $H$. For infinite
$\lambda$ we have $|H|=\lambda$, so Theorem~\ref{thm:qtest} applies.

To reverse \eqref{eq:rankbound} one has to encode $\lambda$ names for
natural numbers in a single kernel class. The group $\Q^{(\lambda)}$
has a summand for each name. For general $T$ we will use subgroups in
place of summands.

\Needspace{10\baselineskip}
\begin{theorem}\label{thm:rank}
For $\lambda=\operatorname{nfrk}(T)$ the equivalence
\begin{equation}\label{eq:rankiff}
 \mathcal K^{\loc}_B(T)=0 \quad\Longleftrightarrow\quad
 \WD(\lambda,\omega)
\end{equation}
holds for every complete Boolean algebra $B$ in each of the following
cases.
\begin{enumerate}
\item $\lambda\le\aleph_0$.
\item $T$ contains an internal direct sum of $\lambda$ non-Whitehead
subgroups.
\item $\operatorname{non}(\mathcal M)\le\lambda\le\mathfrak c$, where
$\operatorname{non}(\mathcal M)$ is the smallest cardinality of a
nonmeager subset of $\omega^\omega$.
\end{enumerate}
If every Whitehead group is free, \eqref{eq:rankiff} holds for all
torsion-free $T$ and all $B$. In particular it holds in $V=L$ by
Shelah's theorem \cite[Theorem~0.1(A)]{Sh75}.
\end{theorem}

\subsection{Prescribing classes on subgroups}

For $A\le T$ the restriction $\mathcal K_b(T)\to\mathcal K_b(A)$ is
surjective. In \eqref{eq:kerZ} a representative $A\to U_{B\rest b}(\Z)$
extends to $T$ by divisibility. More generally, if the $A_i\le T$ form
an internal direct sum, we can prescribe a class on each $A_i$ at once.
Choose representatives, combine them on $\bigoplus_i A_i$ and extend.
This construction takes place before sheafification, so all the
prescribed classes must vanish on any one piece on which the resulting
class vanishes.

\begin{lemma}\label{lem:indep}
If $\lambda=\operatorname{nfrk}(T)$ is uncountable, then $T$ contains
an internal direct sum of $\lambda$ nonfree subgroups, each of size
at most $\lambda$.
\end{lemma}

\begin{proof}
Theorem~3 of Blass and Shelah \cite{BS} gives pairwise disjoint
subgroups. We explain how to obtain independence from their proof.
Remove a free summand so that the remaining group has cardinality
and nonfree rank $\lambda$.

Suppose first that $\lambda$ is regular. The filtration
$(T_\alpha)_{\alpha<\lambda}$ of \cite[Lemmas~9--11 and Section~3]{BS}
comes with a stationary set $S_0\subseteq\lambda$ and sets
$X_\alpha\subseteq T_{\alpha+1}$ for $\alpha\in S_0$. Each $X_\alpha$
is independent modulo $T_\alpha$. For every stationary $S_1\subseteq S_0$
the purification of the subgroup generated by the $X_\alpha$ with
$\alpha\in S_1$ is nonfree. The full union of the $X_\alpha$ is
independent, as one sees by reducing a finite relation modulo
$T_\alpha$ for the largest index occurring in it. Partition $S_0$ into
$\lambda$ disjoint stationary sets as in \cite[Section~3]{BS}.
Purification stays inside the rational span of each part. These spans
form a direct sum, and hence so do the resulting groups.

For singular $\lambda$, Lemma~14 of \cite{BS} gives subgroups
$T_\xi$ for $\xi<\operatorname{cf}\lambda$ such that
\[
 |T_\xi|=\operatorname{nfrk}(T_\xi)=\lambda_\xi,\qquad
 \sum_{\eta<\xi}|T_\eta|<\lambda_\xi<\lambda,
\]
where the $\lambda_\xi$ are regular uncountable cardinals cofinal in
$\lambda$. At each step we can require $\lambda_\xi$ to exceed both
the displayed sum and the corresponding term of a fixed cofinal
sequence. Inside $T_\xi$ take a direct sum $P_\xi$ of $\lambda_\xi$
nonfree subgroups by the regular case. Each element of
$P_\xi\cap\sum_{\eta<\xi}T_\eta$ has finite support in $P_\xi$.
Discard all summands meeting any of these supports. Fewer than
$\lambda_\xi$ summands are lost, and the remaining sum meets the whole
earlier sum trivially. Together these families give $\lambda$ independent
subgroups.
\end{proof}

\subsection{Encoding the possible values of a name}

For a name $u$ for a natural number write
$D_c(u)=\{j<\omega:c\wedge\bv{u=\ck j}>0\}$.
The next lemma allows a change of source. This will matter in
Section~\ref{sec:mathias}, where independence is available in a quotient.

\begin{lemma}\label{lem:robust}
Let $\pi:A\to P$ be a homomorphism of torsion-free groups. Suppose
$\chi:P\to\mathbb T$ is a character such that $\chi\pi$ has no real
lift. For every name $u$ for a natural number below $b>0$, there is a
class $\xi\in\mathcal K_b(P)$ such that for every $0<c\le b$,
\[
 (\pi^*\xi)|_c=0\quad\Longleftrightarrow\quad D_c(u)\text{ is finite}.
\]
In particular, every torsion-free non-Whitehead group $A$ has
this property with
$P=A$ and $\pi=\id_A$.
\end{lemma}

\begin{proof}
Choose rational characters $q_j$ on $P$ whose reductions converge
pointwise to $\chi$ by Lemma~\ref{lem:approx}. Use \eqref{eq:kerZ}
to define $\xi$ by the map
\[
 P\longrightarrow U_{B\rest b}(\Z),\qquad
 t\longmapsto [\lfloor q_u(t)\rfloor].
\]
If $D_c(u)$ is finite, this map vanishes on $c$.

Conversely, suppose $(\pi^*\xi)|_c=0$. By \eqref{eq:char-bound} the
integral character name correcting $q_u\pi$ on $c$ differs from it by
a ground-model bound at each $a\in A$. On
$c_j=c\wedge\bv{u=\ck j}>0$ the character $q_j\pi$ is fixed. Hence
each value of the correction has finite range there. Evaluating at
one point of $S_{c_j}$ gives $h_j\in\Hom(A,\Z)$, with the same bounds
for all $j$. In particular,
\begin{equation}\label{eq:possible-lifts}
 \sup_{j\in D_c(u)} |q_j(\pi a)-h_j(a)|<\infty
 \qquad(a\in A).
\end{equation}
The compact closure of these corrected characters has closed image
under reduction. If $D_c(u)$ were infinite, this image would contain
$\chi\pi$, contrary to the hypothesis. Finally, the connecting map
from $\Hom(A,\mathbb T)$ onto $\Ext^1(A,\Z)$ supplies the required
$\chi$ for $\pi=\id_A$ when $A$ is torsion-free and non-Whitehead.
\end{proof}

The torsion-free hypothesis matters here. For $A=\Z/2\Z$ ordinary
$\Ext^1(A,\Z)$ is nonzero, but $\mathcal K_b(A)=0$ for every $b$
by \eqref{eq:kerZ}.

\begin{proof}[Proof of Theorem~\ref{thm:rank}]
It remains to prove necessity. For finite $\lambda$ there is nothing
to prove. If $\lambda=\aleph_0$, remove a free summand to leave a
countable group of infinite nonfree rank and apply
Theorem~\ref{thm:countable}.

Suppose $\WD(\lambda,\omega)$ fails. Choose $b>0$ and names
$(u_i)_{i<\lambda}$ for natural numbers below $b$ such that
\begin{equation}\label{eq:infinite-range}
 0<c\le b\quad\Longrightarrow\quad
 |D_c(u_i)|=\aleph_0\text{ for some }i<\lambda .
\end{equation}
In case~(ii), use Lemma~\ref{lem:robust} on the $i$th subgroup with
the name $u_i$. Prescribe the resulting classes simultaneously on
$T$. By \eqref{eq:infinite-range} their common extension survives on
every nonzero piece of $b$.

In case~(iii), the independent subgroups need only be nonfree. A
single character without a real lift may be unavailable. Instead we
will require a compact set of lifts for a dense set of characters.
Choose a nonmeager $\mathcal F\subseteq\omega^\omega$ of size at most
$\lambda$. For every infinite $D\subseteq\omega$ there exists
$f\in\mathcal F$ with $f[D]=\omega$. Indeed, for each $k$ the
requirement $k\in f[D]$ defines a dense open set of functions.

Since $\lambda$ is uncountable and $\lambda|\mathcal F|=\lambda$,
Lemma~\ref{lem:indep} supplies independent nonfree groups $A_{i,f}$
indexed by $i<\lambda$ and $f\in\mathcal F$. On each of these groups
choose a sequence $(q_j)$ of rational characters with dense reductions
in the circle character group. This is possible by the construction
in Section~\ref{sec:source}, since $|A_{i,f}|\le\mathfrak c$.
Prescribe on $A_{i,f}$ the class given by the floors of $q_{f(u_i)}$.
If the common extension vanished on $0<c\le b$, choose $i$ as in
\eqref{eq:infinite-range} and then $f$ with $f[D_c(u_i)]=\omega$.
The argument giving \eqref{eq:possible-lifts} would furnish pointwise
bounded real lifts of the entire dense sequence on $A_{i,f}$. Their
compact closure would map onto all circle characters, contradicting
Lemma~\ref{lem:compact-lifts}. This proves (iii).

If every Whitehead group is free, Lemma~\ref{lem:indep} gives (ii)
whenever (i) does not apply.
\end{proof}

\begin{corollary}\label{cor:direct}
For a torsion-free direct sum of countable groups, \eqref{eq:rankiff}
holds in $\mathsf{ZFC}$ for every $B$.
\end{corollary}

\begin{proof}
Every countable nonfree torsion-free group contains a nonfree subgroup
$A$ of finite rank, by the exhaustion argument in
Theorem~\ref{thm:countable}. If $A$ were Whitehead, reduction from
$\Hom(A,\R)$ onto $\Hom(A,\mathbb T)$ would cover the latter group
by countably many compact images, since the domain is a finite-dimensional
real vector space. By the Baire theorem one image has interior. Finitely
many translates cover the compact group. Lifting the translations gives
a compact set of real lifts, contrary to Lemma~\ref{lem:compact-lifts}.
The original group is also non-Whitehead, since restriction onto
$\Ext^1(A,\Z)$ is surjective.

If $\lambda$ is uncountable, at least $\lambda$ of the given summands
are nonfree, since their sum complements the free summands. Apply
Theorem~\ref{thm:rank}(ii). For smaller $\lambda$ apply part~(i).
\end{proof}

\begin{proposition}\label{prop:dense-test}
Suppose $\lambda=\operatorname{nfrk}(T)\ge\aleph_1$. Let $b>0$ and
let $D$ be an order-dense subset of $(B\rest b)^+$ of size at most
$\lambda$. If every $p\in D$ admits a partition into $\mu_p$ nonzero
pieces with $\mu_p$ infinite and $2^{\mu_p}\ge\lambda$, then
$\mathcal K^{\loc}_B(T)\ne0$.
\end{proposition}

\begin{proof}
Use Lemma~\ref{lem:indep} to assign an independent nonfree subgroup
of size at most $\lambda$ to each $p\in D$. On that subgroup the
partition of $p$ gives a nonzero kernel class over $p$ by
Proposition~\ref{prop:universal-class} and the mixing argument following
it. Extend by zero on $b\wedge\neg p$ and prescribe all these classes
simultaneously. The resulting class on $T$ survives on every $p\in D$,
hence on every nonzero piece of $b$.
\end{proof}

\subsection{Equal nonfree ranks with different local kernels}

\begin{proposition}\label{prop:indep}
Relative to the consistency of $\mathsf{ZFC}$, there is a model in
which every atomless complete Boolean algebra admits two torsion-free
groups of equal cardinality, rank and nonfree rank, exactly one of
which has zero local kernel. In the same model there is an atomless
complete Boolean algebra for which both groups can be chosen Whitehead.
\end{proposition}

\begin{proof}
Apply Eklof and Shelah \cite[Proposition~4.2]{ES} with $R=\Z$ and
$K=\Z^{(\nu)}$. In a single model of $\mathsf{ZFC}+\mathsf{GCH}$,
for every infinite cardinal $\nu$ there is a nonfree group in
$\mathcal W_\nu$. Each subgroup of size at most $\nu$ belongs to
$\mathcal W_\nu$ and is therefore free by the free presentation
argument of Corollary~\ref{cor:cohensmall}. In particular the group is
torsion-free. Removing a free summand gives $G$ with
\[
 G\in\mathcal W_\nu,\qquad
 |G|=\operatorname{rank}G=\operatorname{nfrk}(G)=\lambda>\nu .
\]

Given an atomless $B$, take $\nu\ge|B|$. Each $C_{B\rest b}(\Z)$ has
size at most $\nu$, by the finite clopen partition description.
Thus $\cE^1_{B\rest b}(G,\Z)=0$ for every $b$, and both kernels
vanish. The divisible group $\Q^{(\lambda)}$ has no nonzero free
summand, so has the same three cardinals. Its local kernel is nonzero
by Theorem~\ref{thm:qtest}, since an atomless $B$ fails
$\WD(|B|,\omega)$ by the proof of Corollary~\ref{cor:atomic}.

For the Whitehead pair first choose $G_1$ as above for some infinite
$\nu_1$. Take the test algebra $B$ of Theorem~\ref{thm:source}(ii)
for $G_1$. It is atomless because the rational basis is infinite,
and $\mathcal K^{\loc}_B(G_1)\ne0$. Now choose $G_0$ for
$\nu_0\ge\max\{|B|,|G_1|,\nu_1\}$. The groups $G_0$ and
$G_0\oplus G_1$ both belong to $\mathcal W_{\nu_1}$. Only the first
has zero local kernel. Their ranks and cardinalities agree, and so
do their nonfree ranks by monotonicity under inclusion. Indeed, for
$A\le H\oplus F$ with $F$ free, the projection of $A$ onto its image
in $F$ splits, leaving the kernel $A\cap H$.
\end{proof}

Consequently even for the Cohen algebra, the assertion that
\eqref{eq:rankiff} holds for all torsion-free groups is independent
of $\mathsf{ZFC}$, assuming consistency. The criterion
\eqref{eq:collapse} holds in both models.

\section{Mathias forcing below the continuum}\label{sec:mathias}

For the Cohen algebra the coefficient group in \eqref{eq:collapse}
has rank $\mathfrak c$. Can a forcing that adds an unbounded real
require only countably many generators in that test? We will construct
such a forcing. The reason is that a family of fewer than $\mathfrak c$
clopens can be made countable by restriction to a suitable condition.

Throughout this section assume $\mathsf{MA}+\neg\mathsf{CH}$, which
is consistent relative to $\mathsf{ZFC}$ by the Solovay--Tennenbaum
iteration \cite{ST}. Recall that $G\in\mathcal W_{\aleph_0}$ means
$\Ext^1(G,M)=0$ for every countable abelian group $M$.

\begin{theorem}\label{thm:mathias}
There exists an atomless complete Boolean algebra $B_*$ with a
$\sigma$-centered dense forcing that adds a dominating real, such
that for every torsion-free group $T$ of cardinality $<\mathfrak c$,
\begin{equation}\label{eq:mathias}
 \mathcal K^{\loc}_{B_*}(T)=0
 \quad\Longleftrightarrow\quad
 T\simeq H\oplus G,\qquad
 \operatorname{rank}H<\omega,\quad G\in\mathcal W_{\aleph_0}.
\end{equation}
The forward implication holds for any complete Boolean algebra $B$
failing $\WD(\omega,\omega)$. Both assertions hold more generally if
$\operatorname{nfrk}(T)<\mathfrak c$.
\end{theorem}

\subsection{Extending partial splittings}

A group $G$ is $\aleph_1$-free if every countable subgroup is free.
Such a group is a \emph{Shelah group} if for each countable $L\le G$
there is a countable $L'\le G$ containing $L$ such that
\[
 C\le G,\quad |C|\le\aleph_0,\quad C\cap L'=L
 \quad\Longrightarrow\quad C/L\text{ is free}.
\]
At cardinality $\aleph_1$ the Shelah groups, Whitehead groups and
members of $\mathcal W_{\aleph_0}$ coincide under our assumptions
\cite[Theorem~1.1]{Sh79}, \cite[pp.~303--304]{EMS}. We will use this
equivalence at $\aleph_1$ and one implication below $\mathfrak c$.
For clarity we give the latter argument in the language of partial
splittings of \cite[Theorem~3.5]{Sh74}. See also
\cite[Remark~(1) after Conclusion~1.2]{Sh79}.

\begin{lemma}\label{lem:shelah-small}
If $G$ is a Shelah group and $|G|<\mathfrak c$, then
$G\in\mathcal W_{\aleph_0}$.
\end{lemma}

\begin{proof}
Fix an extension $0\to M\to E\to G\to0$ with $M$ countable.
Order its partial splittings on pure finite-rank subgroups by
extension. Each such subgroup is countable and hence free of finite
rank. Enlarging the domain to include any one element and taking
its purification gives another such subgroup, in which the original
domain splits by purity. Thus the conditions covering each element
are dense. By $\mathsf{MA}$ it suffices to prove the countable chain
condition.

Suppose $\mathcal A$ is an uncountable antichain. Fix a rational basis
of $G\otimes\Q$. Each domain has finite support in this basis, and
there are only countably many conditions on any fixed finite support
since the domains are finitely generated and the fibres in $E$ are
countable. By the $\Delta$-system lemma, thin $\mathcal A$ to an
uncountable family whose supports meet pairwise in the same finite
set $R$, each support strictly containing $R$.

Choose a countable pure subgroup $L$ containing
$G\cap\operatorname{span}_{\Q}R$ with the following property. If a
condition $q$ on a subgroup of $L$ is compatible with some member
of $\mathcal A$, then there exist $p'\in\mathcal A$ and a common
extension of $q$ and $p'$ with domain inside $L$. To construct $L$,
start with the indicated intersection. At
each of countably many stages consider all conditions with domain in
the current countable group. For each of the countably many cases
where a common extension exists, include the domain of one such
extension and purify the enlarged group. Take the union. Every
condition with domain inside the union already has its domain inside
some stage, by finite generation.

Let $L'$ witness the Shelah condition for $L$. Choose $p\in\mathcal A$
whose support outside $R$ misses the countable support of $L'$.
The purification $C$ of $L+\operatorname{dom}p$ in $G$ then meets
$L'$ in $L$. Indeed, if $x\in C\cap L'$, write $nx=\ell+y$ with
$n>0$, $\ell\in L$ and $y\in\operatorname{dom}p$. Then $y\in L'$
has support in $R$, so $y\in L$. Purity gives $x\in L$.
As $C$ is countable and $C/L$ has finite rank, the Shelah condition
gives $C=L\oplus P$ with $P$ free of finite rank.

Choose a finite-rank pure $L_0\le L$ containing the projection of
$\operatorname{dom}p$ to $L$. Extend $p$ to $L_0\oplus P$ by purity.
Its restriction to $L_0$ has a common extension with $p$, so the
choice of $L$ gives a common extension with some $p'\in\mathcal A$
on a domain $L_1\subseteq L$. In particular $p'\ne p$, since the
support of $p$ has a nonempty part outside $R$ disjoint from that
of $L$. Combining this extension on $L_1$ with the chosen splitting
on $P$ gives a splitting on $L_1\oplus P$ extending both $p'$ and
$p$. Indeed the splitting on $L_1$ agrees on $L_0$ with the extension of $p$.
The quotient $C/(L_1\oplus P)\simeq L/L_1$ is torsion-free, so the
new domain is pure in $C$, hence in $G$. This contradicts the
choice of $\mathcal A$. A filter meeting the dense sets above now
gives a splitting on all of $G$.
\end{proof}

\subsection{What failure of weak distributivity forces}

\begin{proof}[Proof of necessity in Theorem~\ref{thm:mathias}]
Suppose $|T|<\mathfrak c$, $\mathcal K^{\loc}_B(T)=0$ and
$\WD(\omega,\omega)$ fails. By restriction and
Theorem~\ref{thm:countable}, every countable subgroup of $T$ has
finite nonfree rank.

\smallskip
\noindent\emph{Removing a finite-rank subgroup.}
There is a pure finite-rank subgroup $H$ such that $G=T/H$ is
$\aleph_1$-free. Otherwise, starting with $H_0=0$, we could choose
increasing pure finite-rank subgroups $H_n$ with every
$H_{n+1}/H_n$ nonfree. Indeed, in $T/H_n$ take a nonfree countable
subgroup, choose a nonfree finite-rank subgroup in it as in
Corollary~\ref{cor:direct}, and purify in the quotient. The preimage
gives $H_{n+1}$. Write the countable union as
$\bigcup_n H_n=A=P\oplus F$, where $P$ has finite rank and $F$ is
free. Some $H_n$ contains a rational basis of $P$, hence $P$ by purity.
The pure finite-rank subgroup $H_n/P$ of $F$ is a direct summand.
Indeed, it is finitely generated and lies in a finite free summand,
where purity gives a splitting. Thus $A/H_n$ is free, contradicting
the choice of $H_{n+1}$.

\smallskip
\noindent\emph{Finding independent quotients.}
Suppose $G$ fails the Shelah condition at $L_0$. We may replace
$L_0$ by its purification $L$. For any countable $L'\supseteq L$,
take $C$ with $C\cap L'=L_0$ and $C/L_0$ nonfree. Then
$(C+L)\cap L'=L$ and $(C+L)/L\simeq C/L_0$.

Recursively choose countable $C_\alpha$ for $\alpha<\omega_1$ with
\[
 C_\alpha\cap\Bigl(L+\sum_{\beta<\alpha}C_\beta\Bigr)=L,
 \qquad C_\alpha/L\text{ nonfree}.
\]
The sum at each stage is countable, so failure at $L$ permits this
choice. Partition $\omega_1$ into countably many uncountable sets
$I_n$ and put $G_n=\sum_{\alpha\in I_n}C_\alpha$. The groups $G_n/L$
form an internal direct sum in $G/L$. Each $G_n$ has size $\aleph_1$
and fails the Shelah condition at $L$. In fact any countable $L'$
between $L$ and $G_n$ uses only countably many indices, and a remaining
$C_\alpha$ witnesses the failure. Thus each $G_n$ is non-Whitehead.

\smallskip
\noindent\emph{Pulling the classes back to $T$.}
Let $T_n$ be the preimage of $G_n$ in $T$. In the exact sequence
\[
 \Hom(H,\Z)\longrightarrow \Ext^1(G_n,\Z)
       \longrightarrow \Ext^1(T_n,\Z)
\]
the first group embeds in $\Z^{\operatorname{rank}H}$ by restriction
to a rational basis, so it is finitely generated. The middle group
is nonzero and divisible, since multiplication by each positive
integer on $G_n$ is injective and $\Ext^2=0$. Hence the second
arrow has nonzero image. Thus some circle character $\chi_n$ of $G_n$ has no
real lift after pullback to $T_n$. As $L$ is free, $\chi_n|_L$ has a
real lift. Extend that lift to $G_n$ and subtract its reduction from
$\chi_n$. The resulting character factors through $G_n/L$ and still
has no real lift on $T_n$.

Take $b>0$ and names $(u_n)_{n<\omega}$ as in
\eqref{eq:infinite-range}. Apply Lemma~\ref{lem:robust} to
$T_n\to G_n/L$ and $u_n$. Prescribe the resulting classes on the
independent subgroups $G_n/L$ of $G/L$ and pull their common extension
back to $T$. On every $0<c\le b$ the restriction to some $T_n$ is
nonzero. This contradicts $\mathcal K^{\loc}_B(T)=0$.

Hence $G$ is a Shelah group. Lemma~\ref{lem:shelah-small} gives
$G\in\mathcal W_{\aleph_0}$. Since $H$ is countable,
$\Ext^1(G,H)=0$, so $T\simeq H\oplus G$.
\end{proof}

\subsection{A Mathias forcing with simultaneous decisions}

We need a free ultrafilter $\mathcal U$ on $\omega$ with two properties.
\begin{enumerate}
\item Every subfamily of $\mathcal U$ of size $<\mathfrak c$ has a
pseudointersection in $\mathcal U$, that is, a member of $\mathcal U$
contained modulo finite sets in each set of the family.
\item For every increasing $h:\omega\to\omega$ there exists
$D=\{d_0<d_1<\cdots\}\in\mathcal U$ with $d_{i+1}>h(d_i)$ for all $i$.
\end{enumerate}

Two consequences of $\mathsf{MA}$ give the construction. First, any
family of fewer than $\mathfrak c$ subsets of $\omega$ whose finite
intersections are infinite has an infinite pseudointersection. Use
conditions consisting of a finite increasing sequence and a finite list
of sets from the family. Extend the sequence inside the intersection
of the listed sets and enlarge the list. Conditions with the same
sequence are centered. Require arbitrarily long sequences and the
inclusion of each set in the list. Second, every family of fewer
than $\mathfrak c$ functions in $\omega^\omega$ has a common eventual
upper bound. Use arbitrary finite sequences and finite lists of
functions, requiring new entries to exceed all listed functions at
their indices. This also proves regularity of $\mathfrak c$. Otherwise
we could partition $\omega^\omega$ into fewer than $\mathfrak c$
smaller families, bound each family and then bound the resulting
bounds, an impossibility.

Enumerate the subsets of $\omega$ and the increasing functions in two
lists of length $\mathfrak c$. Construct a sequence of infinite sets
decreasing modulo finite sets. At each step take a pseudointersection
of the earlier sets, keep an infinite part either inside or outside
the current subset, and thin it to meet the current growth requirement.
The filter generated modulo finite sets decides every subset, so it
is a free ultrafilter. Regularity puts the stages witnessing membership
of any fewer than $\mathfrak c$ sets below a common stage, giving (i).
Property (ii) persists under passage to infinite subsets, so we may
also require $D$ to lie in any given member of $\mathcal U$.

A Mathias condition $(s,A)$ consists of a finite increasing stem $s$
and a reservoir $A\in\mathcal U$ above $s$. We identify the stem with
its range. A stronger condition appends finitely many points of $A$
in order and shrinks the reservoir. Write $B_*$ for the Boolean
completion. Conditions with the same stem are centered. Two different
choices of the next point are incompatible, so $B_*$ is atomless.
The increasing enumeration $g$ of the generic set dominates every
ground-model $f\in\omega^\omega$. Indeed, shrink the reservoir by
(ii) with $h(k)>\max_{j\le k+1} f(j)$. Once $g(i)$ lies in this
reservoir, $g(i+1)>h(g(i))>f(i+1)$, since $g(i)\ge i$.

Write $D_{>m}=D\setminus[0,m]$. We first record a diagonal consequence
of (i) and (ii). Given $A_t\in\mathcal U$ for each finite
$t\subseteq\omega$, one can choose $D\in\mathcal U$ with
\begin{equation}\label{eq:mathias-diag}
 D\subseteq A_\varnothing,\qquad
 D_{>\max t}\subseteq A_t
 \quad(\varnothing\ne t\subseteq D,\ t\text{ finite}).
\end{equation}
Take a pseudointersection in $\mathcal U$ inside $A_\varnothing$.
For each $m$ choose a cutoff beyond which it lies in all $A_t$ for
$t\subseteq[0,m]$. Thin the pseudointersection by (ii) using an
increasing majorant of the cutoffs.

For each $b\in B_*$ and each condition $(s,A)$ we can decide $b$ by
shrinking $A$ alone. To see this, label a finite continuation
$t\subseteq A$ with $+$ or $-$ if some reservoir inside $A$ at stem
$s\cup t$ forces $b$ or its complement, respectively. The sign is
unique since reservoirs intersect in $\mathcal U$. Leave $t$ unlabelled
if neither choice is possible.

At any unlabelled $t$, a set in $\mathcal U$ of next points gives
unlabelled continuations. Otherwise a set in $\mathcal U$ of next
points $k$ would give a common sign. Choose deciding reservoirs for
$t\cup\{k\}$. Apply \eqref{eq:mathias-diag} to these reservoirs
indexed by singletons $\{k\}$, taking the set of those next points
at $\varnothing$. In the resulting reservoir every extension choosing
a next point forces the same sign. Such extensions are dense, so $t$
would have that sign. Now if $\varnothing$ were unlabelled, apply
\eqref{eq:mathias-diag} to the sets of unlabelled successors at all
unlabelled $t$, using $A$ at the other indices. Every finite continuation
inside the resulting reservoir would be unlabelled, contrary to density
of decisions.

\begin{lemma}\label{lem:compress}
Let $\mathcal B\subseteq B_*$ have size $<\mathfrak c$. Every
condition $(s,A)$ admits a strengthening $(s,E)$ of Boolean value $e$
such that all $e\wedge b$ for $b\in\mathcal B$ lie in one countable
Boolean subalgebra of $B_*\rest e$.
\end{lemma}

\begin{proof}
For $b\in\mathcal B$ and finite $t\subseteq A$ choose a reservoir
$A_{b,t}\subseteq A$ deciding $b$ at stem $s\cup t$. By (i) take a
pseudointersection $D\in\mathcal U$ of all these reservoirs inside
$A$. For each $b$ let $h_b(m)$ be a cutoff beyond which $D$ is
contained in all $A_{b,t}$ with $t\subseteq A\cap[0,m]$. Take an
increasing common eventual upper bound $h$ of the $h_b$. Use (ii) to
thin $D$ to $E=\{e_0<e_1<\cdots\}\in\mathcal U$ with
$e_{i+1}>h(e_i)$.

For a fixed $b$ choose $m=e_i$ large enough that $h_b(m)\le h(m)$.
Then $E_{>m}\subseteq A_{b,t}$ for every $t\subseteq E\cap[0,m]$.
Consequently every condition in the finite family
\[
 \bigl\{(s\cup t,E_{>m}):t\subseteq E\cap[0,m]\bigr\}
\]
decides $b$. These conditions form a maximal antichain below $(s,E)$,
since they specify exactly the new points through $m$. Thus $e\wedge b$
is a union of cells of this partition. The cutoff may depend on $b$,
but the algebra generated by the partitions for all $m=e_i$ is
countable.
\end{proof}

\subsection{Splitting after restriction}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:mathias}]
Let $G\in\mathcal W_{\aleph_0}$ with $|G|<\mathfrak c$. We show that
the entire presheaf $b\mapsto\cE^1_{B_*\rest b}(G,\Z)$ sheafifies to
zero. On a free resolution of $G$ with fewer than $\mathfrak c$
generators, represent a section over $b>0$ by a map
$K\to C_{B_*\rest b}(\Z)$ from the relation group. The fibres of the
images of a basis of $K$ use fewer than $\mathfrak c$ clopens in total.
Below any condition in $b$, apply Lemma~\ref{lem:compress} to these
clopens. On the resulting piece $e$ the map takes values in the
countable group of integer functions whose fibres belong to the
countable Boolean subalgebra. The map extends over the free term with
values in that group, since $G\in\mathcal W_{\aleph_0}$. Thus the
section vanishes on $e$. Such pieces are dense below $b$, as required.

By Theorem~\ref{thm:source} a finite-rank summand contributes no local
kernel. This proves sufficiency for $|T|<\mathfrak c$. If only
$\operatorname{nfrk}(T)<\mathfrak c$ is assumed, remove a free summand
before applying necessity and restore it as part of $G$. Conversely,
in a decomposition as in \eqref{eq:mathias} we have
$\operatorname{nfrk}(G)\le\operatorname{nfrk}(T)$. Removing a free
summand of $G$ leaves a member of $\mathcal W_{\aleph_0}$ of size
$<\mathfrak c$, to which the argument above applies.
\end{proof}

\begin{corollary}\label{cor:contrast}
Under $\mathsf{MA}+\neg\mathsf{CH}$ there is a nonfree
$\aleph_1$-free group $G$ of size $\aleph_1$ whose local kernel is
zero for $B_*$ and nonzero for the Cohen algebra. For $B_*$ itself,
two groups of nonfree rank $\aleph_1$ can have different answers.
\end{corollary}

\begin{proof}
Take the Shelah group $G$ of cardinality $\aleph_1$ in
\cite[Corollary~8, p.~310]{EMS}. It is not strongly $\aleph_1$-free, hence
is nonfree. Its nonfree rank is $\aleph_1$, since a countable
complement would be free. Apply Lemma~\ref{lem:shelah-small} and
Theorem~\ref{thm:mathias} for $B_*$, and Corollary~\ref{cor:cohensmall}
for the Cohen algebra. Finally, $\Q^{(\aleph_1)}$ has the same nonfree
rank and a nonzero local kernel for $B_*$ by Theorem~\ref{thm:qtest},
since $B_*$ adds a dominating real.
\end{proof}

\section{Derived limits of towers}\label{sec:tower}

Before localization a bound on a name must work on the whole Boolean
algebra. After localization it can depend on a member of a partition.
For inverse sequences the distinction can be seen in a single tower of
free abelian groups.

Let $Y=(Y_n,u_n:Y_{n+1}\to Y_n)_{n<\omega}$ be a tower of abelian groups.
Write
$u_{n,m}:Y_m\to Y_n$ for the composite when $m\ge n$, with $u_{n,n}=1$.
The standard complex computing the derived limit is
\[
 \prod_{n<\omega}Y_n\xrightarrow{\ \Delta\ }\prod_{n<\omega}Y_n,
 \qquad (\Delta z)_n=z_n-u_nz_{n+1},
\]
in degrees zero and one \cite[\S3.5]{Weibel}. Hence
$\theta^1_Y$ in \eqref{eq:limcompare} compares the cokernels of
$\Delta$ on $C_BY$ and $D_BY$. To test its injectivity, start with a
sequence $y$ of finite-range names and ask when a solution of
$\Delta z=y$ in names can be chosen with each $z_n$ of finite range.

\begin{proposition}\label{prop:tower-ml}
If $B$ is infinite, $\theta^1_Y$ is injective exactly when $Y$ is
Mittag--Leffler, with no restriction on the cardinalities of the $Y_n$.
\end{proposition}

\begin{proof}
If for every $m$ the groups $u_{m,n}Y_n$ stabilize as $n$ increases,
exactness of $C_B$ gives the same stabilization for $C_BY$. Its first
derived limit is then zero by the Mittag--Leffler theorem
\cite[Proposition~3.5.7]{Weibel}.

If stabilization fails at $m$, choose $m\le n_0<n_1<\cdots$ so that
$H_i=u_{m,n_i}Y_{n_i}$ strictly decreases. Choose $v_i\in Y_{n_i}$
with $w_i=u_{m,n_i}v_i\in H_i\setminus H_{i+1}$. On a partition
$(b_i)_{i<\omega}$ into nonzero elements put
\[
                  y_{n_i}=\mathbf 1_{S_{b_i}}v_i,
 \qquad y_n=0\quad\text{at the other indices}.
\]
On each $b_i$ only one term can be nonzero. Backward summation gives
a solution there, and mixing gives a solution in $D_BY$.

Any solution in $C_BY$ would satisfy, by summing up to $n_{i+1}-1$,
\[
             z_m(s)\in w_i+H_{i+1}\qquad (s\in S_{b_i}).
\]
All later cosets are contained in $H_{i+1}$, so these cosets are
pairwise disjoint. This contradicts the finite range of $z_m$.
\end{proof}

\begin{remark}\label{rem:tower-injective}
When all $u_n$ are injective, $\theta^{1,\loc}_Y$ is always injective.
Given a solution in names, choose one partition deciding $z_0$.
On each piece $u_nz_{n+1}=z_n-y_n$ determines $z_{n+1}$ uniquely.
Induction gives finite range at every coordinate without further
refining the partition.
\end{remark}

\subsection{A tower that records eventual agreement}

Fix an infinite cardinal $\lambda$ and an abelian group $M$ of cardinality
$\lambda$, for example $\Z^{(\lambda)}$. Put
\[
 T_n(M)=\bigoplus_{k\ge n}M,\qquad
             T_{n+1}(M)\lhook\joinrel\longrightarrow T_n(M).
\]
Changing finitely many entries of a sequence has no effect on its
class in $\lim^1 T(M)$. This is the reason for the eventual bound below.

\Needspace{7\baselineskip}
\begin{theorem}\label{thm:tower-slalom}
The following conditions are equivalent.
\begin{enumerate}
\item $\theta^1_Y$ is onto for every tower with $|Y_n|\le\lambda$.
\item $\theta^1_{T(M)}$ is onto.
\item For each name $\dot f$ for a function $\ck\omega\to\ck\lambda$
there is a ground-model sequence $F=(F_n)_{n<\omega}$ of finite
subsets of $\lambda$ such that
\begin{equation}\label{eq:tower-slalom}
 1_B\Vdash (\exists N<\omega)(\forall n\ge N)\quad
                           \dot f(n)\in\ck F(n).
\end{equation}
\end{enumerate}
With the maps in \textup{(i)} and \textup{(ii)} replaced by their
localizations, these two conditions are equivalent to $\WD(\omega,\lambda)$.
In this case the localized maps in \textup{(i)} are all isomorphisms.
\end{theorem}

\begin{proof}
Clearly (i) implies (ii). To extract (iii) from (ii), for any abelian
group $L$ sum down the columns of the triangular array $y_n(k)$,
$n\le k$. This gives an isomorphism
\begin{equation}\label{eq:column-sums}
 \lim\nolimits^1 T(L)\xrightarrow{\ \sim\ } L^\omega/L^{(\omega)},
 \qquad [y]\longmapsto
       \left[\left(\sum_{n\le k}y_n(k)\right)_{k<\omega}\right].
\end{equation}
For $\Delta z$ the column sum is $z_0(k)$, of finite support in $k$.
Conversely, if the column sums have finite support, so do the rows
$z_n(k)=\sum_{n\le i\le k}y_i(k)$ for $k\ge n$, since only finitely
many rows were omitted. These give $\Delta z=y$. Using the diagonal
alone realizes every sequence of column sums.

Since a finite set in a direct sum has a common finite support,
$C_BT(M)=T(C_B(M))$. Apply \eqref{eq:column-sums} to $C_B(M)$ and
apply it again to $\ck M$ in the Boolean universe. The sum defining
each coordinate commutes with the comparison. Thus a named sequence
comes from the left precisely when it is forced to agree eventually
with a sequence of finite-range names. Enumerate $M$ by $\lambda$ in
$V$ and take the finite sets of possible indices. This gives (iii).

Conversely, use injections $Y_n\hookrightarrow\lambda$ to encode
the coordinates of a named representative $y$. Apply (iii) and
replace $y_n$ by zero wherever its code lies outside $F_n$. Each new
coordinate has finite range. The difference is forced to have finite
support and is therefore a boundary by backward summation. This proves (i).

Locally, the same column sums give \eqref{eq:tower-slalom} on a
partition, with $F$ depending on the piece. Refine to decide the
cutoff and the finitely many earlier values. Enlarging the
corresponding $F_n$ yields capture at every index on each piece,
which is $\WD(\omega,\lambda)$. Conversely this law makes every
named cochain locally finite-range in all coordinates at once. It
applies equally to representatives and to solutions of $\Delta z=y$,
proving both assertions.
\end{proof}

\begin{corollary}\label{cor:tower-global}
The global conditions of Theorem~\ref{thm:tower-slalom} hold exactly
when $B$ satisfies $\WD(\omega,\omega)$ and the following antichain
bound holds.
\begin{enumerate}
\item If $\lambda=\aleph_0$, every antichain has size $<\mathfrak b$.
\item If $\lambda>\aleph_0$, every antichain is countable.
\end{enumerate}
\end{corollary}

\begin{proof}
For $\lambda=\aleph_0$, taking maxima of $F_n\cup\{0\}$ or using
finite initial segments converts \eqref{eq:tower-slalom} into eventual
domination by a single ground function on $1_B$. Weak distributivity
gives a maximal antichain with one bound on each member. Fewer than
$\mathfrak b$ bounds admit a common eventual upper bound. Conversely
a global bound implies the local law, and mixing an unbounded family
along an antichain of size $\mathfrak b$ would contradict the global bound.

For uncountable $\lambda$ an uncountable antichain would let us mix
$\aleph_1$ distinct constant sequences. All the constants would have
to occur in the countable set $\bigcup_n F_n$. Conversely, under the
countable chain condition each coordinate has at most countably many
possible values. Code them by integers and apply the countable case,
using $\aleph_0<\mathfrak b$.
\end{proof}

\section{Injective modules and new reals}\label{sec:ring}

Over a left Noetherian ring a map from a left ideal is specified by
finitely many values. This explains both why injectives survive forcing
and how to witness failure of preservation. An increasing sequence of
ideals lets us prescribe one more value at each step. A Cohen real can
make the resulting map impossible to extend, even after a finite-range
correction on each element of the ideal.

\begin{theorem}\label{thm:ring-noeth}
Let $B_0$ be the regular open algebra of Baire space $\omega^\omega$.
The following are equivalent for a ring $R$.
\begin{enumerate}
\item $R$ is left Noetherian.
\item For every complete Boolean algebra $B$, the functors $C_B,D_B$
preserve injective left $R$-modules.
\item Every ground-model injective left $R$-module remains injective
over $\ck R$ in every forcing extension.
\item For $B_0$ alone, $\theta^1_{R/J,M}$ is onto for every countably
generated left ideal $J$ and every injective left module $M$.
\end{enumerate}
\end{theorem}

\begin{proof}
If (i) holds, every cyclic module $R/J$ has a resolution by free modules
of finite rank in each degree. Lemma~\ref{lem:fp} and Baer's criterion
give (ii). For (iii) one must also account for ideals formed in the
extension. Consider the ground-model tree of finite sequences in $R$
in which each entry lies outside the left ideal generated by its
predecessors. It is well founded by (i), and its ordinal rank function
still witnesses well-foundedness in the extension. Finite sequences
are absolute. An ideal with no finite generating set would therefore
give a branch through this tree. Hence every ideal in the extension is
generated by a ground-model tuple and belongs to $V$. A map from it
to a checked module is determined by another finite tuple. All the
relations on the generators hold for that tuple already in $V$, so
the map extends by Baer's criterion there. This proves (iii).
Either (ii) or (iii) makes the target in (iv) zero by
\eqref{eq:bool}.

Suppose (i) fails. Choose finitely generated left ideals
$I_0\subsetneq I_1\subsetneq\cdots$, put $J=\bigcup_j I_j$ and take
$a_j\in I_{j+1}\setminus I_j$. For an injective cogenerator $E$ choose
$h_j:R\to E$ vanishing on $I_j$ but nonzero at $a_j$, by separating
$a_j+I_j$ from zero in $R/I_j$. The product $M=E^{\omega\times\omega}$
is injective.

Let $g\in\omega^\omega$ be Cohen generic. For $a\in J$ put
\[
 f(a)_{j,k}=
 \begin{cases}
 h_j(a)& k=g(j),\\
 0& k\ne g(j).
 \end{cases}
\]
For each $a\in I_N$ all rows with $j\ge N$ vanish. Thus $f(a)$
uses only a finite initial segment of $g$ and belongs to $\ck M$.
The formula is linear, so it defines a ground-model map
$f:J\to D_{B_0}(M)$.

In the cokernel presentation of $\Ext^1_R(R/J,D_{B_0}(M))$, subtracting
a map from $R$ amounts to subtracting $a\mapsto ad$ for a single
$d\in D_{B_0}(M)$. If (iv) held, we could therefore arrange
\[
                    f(a)-ad\in C_{B_0}(M)\qquad(a\in J).
\]
A nonempty basic open set decides $d$ as one ground-model array.
Choose $j$ beyond its defining stem. On that open set the nonzero
entry $h_j(a_j)$ in row $j$ of $f(a_j)$ can occupy infinitely many
positions. Subtracting a fixed row of $a_jd$ preserves this infinite
range, contradicting the displayed condition.
\end{proof}

\subsection{A fixed ring and a varying Boolean algebra}

We now fix all three algebraic inputs. Let
\[
 R=\prod_{j<\omega}\F_2,\qquad J=\bigoplus_{j<\omega}Re_j,\qquad
 A=R/J,\qquad M=W^\omega,
\]
where $e_j$ is the $j$th coordinate idempotent, $W$ is a vector space
of countably infinite dimension over $\F_2$, and $R$ acts coordinatewise.
The $j$th factor is injective since maps into it are linear maps from
$e_j(-)$ to $W$ and $e_j(-)$ is exact. Thus $M$ is injective.

For $T=C_B,D_B$, a homomorphism $J\to T(M)$ specifies a value in
$e_j T(M)=T(W)$ for each $j$. Restriction from $R$ reads off the rows
of one element of $T(M)$. The rows jointly determine this element,
since equality in every coordinate forces equality of sequences. Hence
\begin{equation}\label{eq:ring-rows}
 \Ext^1_R(A,T(M))\simeq
 \left(\prod_{j<\omega}T(W)\right)\big/T(M).
\end{equation}
For $D_B$ the numerator permits arbitrary named sequences of members
of $\ck W$. The denominator permits names for old sequences. Since
$W$ is countably infinite, this Ext group is zero exactly when $B$
adds no reals. Surjectivity asks which new sequences can be changed
by an old sequence to leave only finitely many possibilities in each row.

\begin{theorem}\label{thm:ring-bounding}
For these $R,A,M$ put $b=\bv{\text{there exists a new binary real}}$.
Then $\theta^1_{A,M}$ is surjective exactly when $B$ satisfies
$\WD(\omega,\omega)$ and every antichain of nonzero elements below
$b$ has cardinality $<\mathfrak b$.
\end{theorem}

\begin{proof}
By \eqref{eq:ring-rows} the required decomposition for an arbitrary
named sequence $f$ is
\begin{equation}\label{eq:ring-decomp}
 f_j=u_j+d_j,\qquad u_j\in C_B(W),\qquad d\in D_B(M).
\end{equation}
Choose an enumeration $(w_k)_{k<\omega}$ of $W$ without repetitions.
For a name $g:\omega\to\omega$ take $f_j=w_{g(j)}$. On each piece
deciding $d$ as a ground sequence $a$, the possible values of $f_j$
lie in the translate by $a_j$ of the finite range of $u_j$. Hence
$g$ has a ground bound on that piece. This proves weak distributivity.

For the antichain bound suppose $0<b_i\le b$, $i<\mathfrak b$, are
pairwise disjoint. Choose an unbounded family $(h_i)_{i<\mathfrak b}$
in $\omega^\omega$. On $b_i$ choose a name $r_i$ for a new binary real.
Index a basis of $W$ by $\omega\times 2^{<\omega}$, with vectors
$v_{k,s}$. We encode increasingly long prefixes of $r_i$ by setting
\[
                  f_j=v_{h_i(j),\,r_i\rest j}\quad\text{on }b_i
\]
and taking zero off the join. If \eqref{eq:ring-decomp} holds, there
is a ground function $H$ bounding, for each $j$, the first indices
of all basis vectors occurring in any possible value of $u_j$.
Choose $i$ with $h_i(j)>H(j)$ for infinitely many $j$. On $b_i$,
for each such $j$ the support of $d_j$ contains exactly one symbol
with first index above $H(j)$. Its second index is $r_i\rest j$.
On a nonzero part of $b_i$ deciding $d$, the union of these prefixes
would recover $r_i$ as a ground real, a contradiction.

Conversely, write $f_j=w_{g(j)}$. Choose a maximal antichain below
$b$ on whose members $g$ has ground bounds by weak distributivity.
There are fewer than $\mathfrak b$ bounds, so one ground function
$h$ eventually dominates all of them. On $b$ put $d_j=f_j$ when
$g(j)>h(j)$ and $d_j=0$ otherwise. This sequence has forced finite
support there, hence belongs to $\ck M$. On $\neg b$ take $d=f$,
since every sequence in $\ck W$ is old there. These choices mix to
give $d\in D_B(M)$, and $u_j=f_j-d_j$ has range in
$\{0,w_0,\ldots,w_{h(j)}\}$.
\end{proof}

\begin{example}\label{ex:ring-random}
Let $B$ be the direct product of $\lambda>0$ copies of the probability
algebra of fair coin measure on $2^\omega$. In each factor the generic
binary sequence differs from every old real since singletons are null.
For a name $g:\omega\to\omega$ choose $h(j)$ so that the event
$g(j)>h(j)$ has measure at most $2^{-j-1}$. The tail sums tend to zero,
so $h$ eventually bounds $g$ almost surely. Working on the coordinate
idempotents gives $\WD(\omega,\omega)$ and $b=1$ for the product.
The idempotents form an antichain of size $\lambda$. Conversely every
antichain has size at most $\lambda\cdot\aleph_0$, since each factor
has only countably many disjoint positive-measure elements in a family.
Thus $\theta^1_{A,M}$ is onto exactly when $\lambda<\mathfrak b$.
\end{example}

\section{Locally compact coefficients}\label{sec:lca}

Let $B$ be infinite and $L$ a locally compact Hausdorff abelian group.
For a discrete source $A$, write $\theta^1_{A,L}$ for the comparison
with target $\cc L$ in its given topology. The compact part of $L$
contributes nothing to the quotient of the two coefficient groups.
It can nevertheless prevent a homomorphism into that quotient from
lifting. We shall see this already for a single Pr\"ufer group.

By \cite[Theorem~4.1(i)]{Sch} write $L\simeq\R^d\times G$ with $K$
compact open in $G$. Set $\Gamma=G/K$ and let $\pi:G\to\Gamma$ be the
projection. The group $\Gamma$ is discrete. To lift $\gamma\in\Gamma[n]$
to an element killed by $n$, choose any preimage $x\in G$ and consider
\[
 \delta_n:\Gamma[n]\longrightarrow K/nK,\qquad
            \gamma\longmapsto nx+nK .
\]
Changing $x$ by an element of $K$ changes $nx$ by an element of $nK$.
Thus $\delta_n$ is well defined, and its kernel consists exactly of the
elements admitting the desired lift. For a prime $p$ put
\begin{equation}\label{eq:lca-tate}
 P_p=\varprojlim_{m\ge1}\Gamma[p^m],\qquad
 H_p=\im\left(P_p\xrightarrow{(\delta_{p^m})_m}
                        \varprojlim_{m\ge1}K/p^m K\right).
\end{equation}
The transition on the left is multiplication by $p$ and that on the
right is reduction. If $p\gamma_{m+1}=\gamma_m$, we can use $px_{m+1}$
as a lift of $\gamma_m$, proving compatibility. These are inverse
limits of topological $\Z_p$-modules. We give $H_p$ the subspace
topology without assuming that it is closed.

\begin{theorem}\label{thm:lca-criterion}
The following criteria hold for $\theta^1_{A,L}$ as $A$ ranges over all
discrete abelian groups.
\begin{enumerate}
\item Surjectivity for all $A$ is equivalent to finiteness of $\Gamma/n\Gamma$
for every $n\ge1$.
\item Injectivity for all $A$ is equivalent to the conjunction of
\begin{enumerate}
\item $\Gamma=\Delta\oplus T$ with $\Delta$ divisible and $T$ of bounded exponent,
\item $\operatorname{im}\delta_n$ finite for all $n\ge1$,
\item $H_p/pH_p$ finite for all primes $p$.
\end{enumerate}
\item Bijectivity for all $A$ is equivalent to $\Gamma$ being a direct sum
of a divisible group and a finite group, with $H_p/pH_p$ finite for every $p$.
\end{enumerate}
For each of these properties, it suffices to test the single group
\begin{equation}\label{eq:lca-test}
 A_*=\Q\oplus(\Q/\Z)\oplus\bigoplus_{n\ge2}\Z/n\Z .
\end{equation}
\end{theorem}

\subsection{The quotient and its finite-order lifts}

For a Hausdorff abelian group $J$ write $C_J=C_B(\cc J)$,
$D_J=D_B(\cc J)$ and $U_J=D_J/C_J$. Both $C_{\R^d}$ and $D_{\R^d}$
are rational vector spaces, so the real summand has zero Ext in
degree one on both sides. Every set-theoretic section of $\pi$ is
continuous. Composing with one gives lifts in $C_G$ and, on the
members of a partition, in $D_G$. Thus $C$ and $D$ both give exact
sequences on $0\to K\to G\to\Gamma\to0$. As $C_K=D_K$ by
Lemma~\ref{lem:compact}, we obtain
\begin{equation}\label{eq:lca-sequence}
 0\longrightarrow C_G\longrightarrow D_G
   \xrightarrow{\ \nu\ } U_\Gamma\longrightarrow0,\qquad
 \nu(d)=[\pi d].
\end{equation}
Since $\Ext^2_{\Z}=0$, the cokernel of $\theta^1_{A,L}$ is
$\Ext^1(A,U_\Gamma)$. Vanishing on all finite cyclic sources is
equivalent to divisibility of $U_\Gamma$, hence to vanishing for all
$A$. Exactness of $U_B$ on discrete groups gives
$U_\Gamma/nU_\Gamma\simeq U_B(\Gamma/n\Gamma)$.
Equation~\eqref{eq:zeroU} proves part~(i), including the test by $A_*$.

Injectivity at $A$ means that every homomorphism $A\to U_\Gamma$ lifts
through $\nu$. This condition passes to direct summands of $A$.
For $A=\Z/n\Z$ it amounts to purity at $n$, since a lift of a generator
must be adjustable by a member of $C_G$ to have $n$-fold multiple zero.

\begin{lemma}\label{lem:lca-pure}
For each $n\ge1$ one has
\begin{equation}\label{eq:lca-purity}
 C_G\cap nD_G=nC_G\quad\Longleftrightarrow\quad
                         |\im\delta_n|<\infty .
\end{equation}
\end{lemma}

\begin{proof}
Fix a partition $(b_i)_{i\ge1}$ of unity into nonzero pieces. If the
image is infinite, choose $x_i\in G$ with $\pi x_i\in\Gamma[n]$ and
the residues $nx_i+nK$ distinct. Paste the constants $x_i$ on $b_i$
to form $d\in D_G$. Then $nd\in D_K=C_K$. A root $y\in C_G$ of
$nd$ would satisfy $\delta_n(\pi y(s))=nx_i+nK$ for $s\in S_{b_i}$,
contradicting the finite range of $\pi y$.

Conversely, suppose the image is finite and $f=nd\in C_G$. On a dense
union of clopens $\pi f$ takes values in $n\Gamma$, hence it does so
everywhere. For each of its finitely many values choose a root in
$\Gamma$ and lift the root to $G$. Subtracting $n$ times the resulting
locally constant map reduces to $f\in C_K$. Now $f\bmod nK$ takes values
in $\im\delta_n$ on a dense union of clopens. This finite subset of the
Hausdorff group $K/nK$ is closed and discrete. Choosing one lift $x$ as
in the definition of $\delta_n$ for each residue, we can subtract $n$
times another locally constant map and reduce to $f:S\to nK$. The
surjection $K\to nK$ is a map of compact Hausdorff spaces, so projectivity
of $S$ supplies a continuous root.
\end{proof}

\subsection{Two tests for infinitely many relations}

\begin{lemma}\label{lem:lca-infinite}
If $\theta^1_{\Q,L}$ is injective, condition \textup{(ii)(a)} holds.
If $\theta^1_{\Z[1/p]/\Z,L}$ is injective, condition \textup{(ii)(c)}
holds at $p$.
\end{lemma}

\begin{proof}
Choose a partition $(b_i)_{i\ge1}$ as above and points $s_i\in S_{b_i}$.
Suppose the chain $j!\Gamma$ does not stabilize. Choose factorials
$n_1<n_2<\cdots$ with $n_i\Gamma\supsetneq n_{i+1}\Gamma$. Choose
$y_i\in G$ such that $x_i=n_i y_i$ satisfies
$\pi x_i\notin n_{i+1}\Gamma$. For each $k$ form $d_k\in D_G$ by
prescribing its value on $b_i$ to be
\[
           0\quad(i<k),\qquad (n_i/n_k)y_i\quad(i\ge k).
\]
Then $d_k-(n_{k+1}/n_k)d_{k+1}$ is supported on $b_k$ with constant
value $y_k$ there. Hence $1/n_k\mapsto\nu(d_k)$ defines a homomorphism
$\Q\to U_\Gamma$, since the $n_k$ are cofinal under divisibility.
If it lifts to $z:\Q\to D_G$, put $f=n_1d_1-z(1)\in C_G$. For each $k$,
\[
 f=(n_1d_1-n_kd_k)+n_k\big(d_k-z(1/n_k)\big).
\]
Both parentheses lie in $C_G$. The first has value $x_i$ on $b_i$ for
$i<k$. Taking $k>j>i$ shows that $\pi f(s_i)$ and $\pi f(s_j)$ differ
modulo $n_{i+1}\Gamma$, contradicting finite range. The stable subgroup
of $j!\Gamma$ is divisible, since every integer divides a sufficiently
late factorial quotient. It splits off and the quotient has bounded exponent.

Next suppose $h_i\in H_p$ are distinct modulo $pH_p$. Choose towers
$(\gamma_{i,m})_m\in P_p$ mapping to $h_i$ and lifts $x_{i,m}\in G$.
For fixed $m$ paste the constants $x_{i,m}$ along $b_i$ to form $d_m$.
Both $p^md_m$ and $pd_{m+1}-d_m$ belong to $D_K=C_K$.
Thus $1/p^m+\Z\mapsto\nu(d_m)$ defines a homomorphism from
$\Z[1/p]/\Z$. If it lifts, write $z_m$ for the lifted generators and
put $f_m=d_m-z_m\in C_G$. Then
\[
 p^mf_m=p^md_m,\qquad pf_{m+1}-f_m=pd_{m+1}-d_m .
\]
Consequently $(\pi f_m(s_i))_m$ is a tower mapping to $h_i$.
Two towers in $P_p$ with equal first entry differ by an element of
$pP_p$. Indeed, shift their difference one place to the left, using
the zero first entry to see that the shifted $m$th term is killed by
$p^m$. It follows that all $\pi f_1(s_i)$ are distinct, again
contradicting finite range.
\end{proof}

\subsection{Lifting coherent towers}

\begin{proof}[Proof of Theorem~\ref{thm:lca-criterion}\textup{(ii)}]
The preceding lemmas give necessity from $A_*$ alone, since
$\Q/\Z=\bigoplus_p\Z[1/p]/\Z$. Moreover, once (a) holds,
$U_\Gamma=U_T\oplus U_\Delta$ is a direct sum of finite cyclic groups,
copies of $\Q$ and Pr\"ufer groups. Indeed $U_T$ has bounded exponent
and $U_\Delta$ is divisible, so the structure theorems for bounded
and divisible groups apply \cite{Fuchs}. Each such summand of
$U_\Gamma$ is isomorphic to a direct summand of $A_*$. Thus injectivity
at $A_*$ lifts each summand inclusion through $\nu$. The lifts define
a homomorphism on the direct sum, giving a section of $\nu$. It remains to construct this splitting from
(a)--(c).

Lemma~\ref{lem:lca-pure} handles $U_T$. On the divisible part, fix a
section $U_\Delta\to D_\Delta$ of the quotient. It exists because
$C_\Delta$ is divisible by division on finite partitions. We can now
start with homomorphisms into $D_\Delta\subseteq D_\Gamma$.

We use one compactness observation twice. Every finitely solvable
system of integral linear equations with constants in $C_K$ has a
solution in $C_K$. For variables indexed by $I$, the closed solution
set in $S\times K^I$ projects onto $S$ by compactness in each fibre.
A continuous section exists by projectivity of $S$. In particular any
map $\Q\to D_\Gamma$ lifts to $D_G$. Choose arbitrary lifts of the
values at $1/m!$ and correct them by elements of $C_K$ to satisfy the
successive multiplication relations. Each finite subsystem is solvable
by starting with a lift at the largest index and multiplying backwards.

Consider a Pr\"ufer $p$-summand and let $d_m\in D_\Delta[p^m]$ be the
images under the fixed section of its standard generators, with
$p d_{m+1}=d_m$. We must correct these names coherently before lifting
them to $D_G$. Choose $g_1,\ldots,g_r\in P_p$ whose images span $H_p/pH_p$.
Let $\bar g_j$ denote their images in $H_p$. The continuous composite
\[
 \Z_p^r\longrightarrow P_p\longrightarrow H_p,\qquad
 (a_j)_j\longmapsto\sum_j a_jg_j\longmapsto\sum_j a_j\bar g_j
\]
is onto. For $h\in H_p$ choose one digit in each coefficient to match $h$
modulo $pH_p$, write the error as $ph'$ with $h'\in H_p$, and repeat on
$h'$. After $m$ steps the error lies in $p^mH_p$, hence has zero
coordinates through level $m$. The resulting $p$-adic coefficients give
exact equality in the inverse limit. In particular $H_p$ is compact
and closed in that limit.

By (b), the names $\delta_{p^m}(d_m)$ are continuous finite-range maps.
Together they define a continuous map $S\to H_p$. Indeed, for fixed
$m$ refine the partitions deciding $d_1,\ldots,d_m$ simultaneously.
On the dense union of the resulting clopens the truncation comes from
an element of $\Delta[p^m]$. By divisibility of $\Delta$ this element
extends to a tower in $P_p$. The projection of $H_p$ to the first $m$
levels is compact and hence closed, so it contains the truncation
at every point of $S$. As this holds for every $m$ and $H_p$ is closed
in the inverse limit, the entire sequence lies in $H_p$. Lift this map to
$\Z_p^r$ by projectivity and then map to $P_p$. Its components
$c_m\in C_\Gamma[p^m]$ satisfy $pc_{m+1}=c_m$ and
$\delta_{p^m}(d_m-c_m)=0$. Thus $d_m-c_m$ lifts piecewise to some
$z_m\in D_G[p^m]$. The discrepancies $p z_{m+1}-z_m$ lie in $C_K$.
We seek $k_m\in C_K$ with
\[
 p^m k_m=0,\qquad p k_{m+1}-k_m=z_m-pz_{m+1}.
\]
Through level $N$ use $k_m=p^{N-m}z_N-z_m$ for $m\le N$. These
differences have zero projection to $D_\Gamma$, so belong to $C_K$.
Compactness gives a simultaneous solution. The elements $z_m+k_m$
are compatible lifts of the original generators modulo $C_G$.
Combining the lifts on all summands proves (ii).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lca-criterion}\textup{(iii)}]
Under (a) the finiteness in (i) is equivalent to $T$ being finite,
as one sees by taking $n$ to be its exponent. In this case (c) already
implies (b). The parametrization by $\Z_p^r$ shows that the projection
of $H_p$ to level $m$ is finite, since it factors through
$(\Z/p^m\Z)^r$. It accounts for every $\delta_{p^m}$-value coming from
$\Delta$, and $T$ adds only finitely many. For general $n$ use the
Chinese remainder decomposition of $K/nK$. For each exact prime power
$p^m$ dividing $n$, the corresponding component of $\delta_n(\gamma)$
is $\delta_{p^m}((n/p^m)\gamma)$.
\end{proof}

\begin{example}\label{ex:lca-tower}
The Pr\"ufer test detects a failure invisible at every finite level.
Fix a prime $p$, take
$K=\prod_{i\ge1}\Z_p$, $\Gamma=\bigoplus_{i\ge1}\Q_p/\Z_p$ discrete,
and set
\[
 G=\{(x,\gamma)\in\textstyle\prod_{i\ge1}\Q_p\times\Gamma:
                 x_i\bmod\Z_p=p^i\gamma_i\ \text{for every }i\}.
\]
The subspace topology makes $K$ compact open with quotient $\Gamma$.
On an element $(a_i/p^m)_i$ modulo $\Z_p$, the map $\delta_{p^m}$
has value $(p^ia_i\bmod p^m)_i$, so its image is finite. The other
primes contribute nothing. Here $P_p$ consists of sequences in $\prod_i\Z_p$
tending to zero $p$-adically, since each reduction has finite support.
Its map to $H_p$ multiplies coordinate $i$ by $p^i$ and is injective.
Hence
\[
             H_p/pH_p\simeq P_p/pP_p\simeq\bigoplus_{i\ge1}\Z/p\Z .
\]
For the last isomorphism, a null sequence divisible termwise by $p$ is
still null after division. Here $H_p$ is not closed. The truncations
of $(p^i)_{i\ge1}$ belong to $H_p$, but their limit would require
the constant sequence $1$ in $P_p$. The comparison is onto for every $A$, and is
injective on every finite cyclic group. It fails to be injective for
$A=\Z[1/p]/\Z$ by Lemma~\ref{lem:lca-infinite}.
\end{example}

\Needspace{16\baselineskip}
\section{Two boundary cases}\label{sec:questions}

The comparison started with the distinction between an integer name
and a continuous integer-valued function. With compact coefficients
this distinction disappears by Lemma~\ref{lem:compact}. For a free
condensed source the same question now concerns the space of generators.

\begin{proposition}\label{prop:free-space}
Let $X$ be a Hausdorff space and let $P=\Z[\cc X]$ be free on its
associated condensed set. Fix any nontrivial complete $B$. The following
are equivalent.
\begin{enumerate}
\item For every compact Hausdorff abelian group $K$ the comparison
for $P,\cc K$ is a local isomorphism in every degree.
\item For $P,\cc{\F_2}$ it is locally surjective in degree zero.
\item Every compact subspace of $X$ is finite.
\end{enumerate}
\end{proposition}

\begin{proof}
Under (iii) every map from a compact Hausdorff test space to $X$
has finite discrete image. Hence $\cc X$ is the discrete condensed set
on the points of $X$, and $P$ is the discrete free group on that set.
Theorem~\ref{thm:derived} and Lemma~\ref{lem:compact} give (i), even
before localization. Clearly (i) implies (ii).

Suppose $X$ contains an infinite compact subspace. Inside it take the
closure $T$ of a countably infinite subset. As a continuous image of
$\beta\mathbb N$, this compact space has cardinality
$\le 2^{2^{\aleph_0}}<\vartheta$. Choose a nonisolated point $t_0$ of
$T$. As in Example~\ref{ex:arbsource}, the
characteristic function of the constant point $t_0$ in $\Phi\cc X$
defines a homomorphism $\Phi P\to\ck{\F_2}$. By \eqref{eq:parts},
local surjectivity gives an actual lift on some nonzero piece $b$.
Restricting this lift to $T$ gives a continuous function
$S_b\times T\to\F_2$. Indeed a map from this compact Hausdorff
space in condensed sets is continuous, as can be checked on a compact
extremally disconnected cover by the quotient topology. Restricting
further to each constant point of $T$ forces the function on every
slice $\{s\}\times T$ to be $\mathbf 1_{\{t_0\}}$. This contradicts
continuity at $t_0$.
\end{proof}

For a general condensed source the triangle
\eqref{eq:slicetriangle} leaves a precise question. Which sources $P$
give local isomorphisms in every degree for all compact Hausdorff
abelian coefficients? Equivalently, for each such $K$ the groups
of derived morphisms from the pullback of $P$ to the shifts of
$\mathcal L_{S_b}\cc K$ must vanish after Boolean sheafification
in $b$.

Return now to discrete sources and integer coefficients. For the
probability algebra of fair coin measure on $2^\omega$,
Example~\ref{ex:ring-random} and \eqref{eq:rankbound} give zero local
kernel at every countable nonfree rank. At nonfree rank $\mathfrak c$
the local kernel is nonzero by Proposition~\ref{prop:dense-test}. Indeed the
algebra has size $\mathfrak c$ by Borel coding and the measures of
initial intervals in the lexicographic order, and each positive
piece admits a countably infinite partition. Under $\mathsf{CH}$ this decides the question up to nonfree
rank $\aleph_1$. In general Theorem~\ref{thm:fixedB} still computes the
support of each individual class. Can one describe the groups on
which all these supports vanish by a direct-sum criterion for the
probability algebra, as in \eqref{eq:collapse} for the Cohen algebra?


\begingroup
\small
\begin{thebibliography}{EMS92}
\setlength{\itemsep}{4pt plus 1pt minus 1pt}\raggedright
\addcontentsline{toc}{section}{References}
\bibitem[BB26]{BB} N.~Bannister and D.~Basak,
\emph{Condensed sets and the Solovay model}, preprint (2026),
\href{https://arxiv.org/abs/2602.09283v2}{arXiv:2602.09283v2}.

\bibitem[BL\v{S}26]{BLS} J.~Bergfalk, C.~Lambie-Hanson and J.~\v{S}aroch,
\emph{Whitehead's problem and condensed mathematics},
J. Eur. Math. Soc. (2026), published online,
\href{https://doi.org/10.4171/JEMS/1764}{doi:10.4171/JEMS/1764}.
Numbering follows \mbox{\href{https://arxiv.org/abs/2312.09122v5}{arXiv:2312.09122v5}}.

\bibitem[BS06]{BS} A.~Blass and S.~Shelah,
\emph{Disjoint non-free subgroups of abelian groups}, in
\emph{Set Theory: Recent Trends and Applications}, Quaderni di
Matematica \textbf{17} (2006), 1--24.
Numbering follows \href{https://arxiv.org/abs/math/0509406}{arXiv:math/0509406}.

\bibitem[EMS92]{EMS} P.~C.~Eklof, A.~H.~Mekler and S.~Shelah,
\emph{Uniformization and the diversity of Whitehead groups},
Israel J. Math. \textbf{80} (1992), 301--321.
\href{https://doi.org/10.1007/BF02808073}{doi:10.1007/BF02808073}.
\href{https://arxiv.org/abs/math/9204219}{arXiv:math/9204219}.

\bibitem[ES91]{ES} P.~C.~Eklof and S.~Shelah, \emph{On Whitehead modules},
J. Algebra \textbf{142} (1991), 492--510.
\href{https://doi.org/10.1016/0021-8693(91)90321-X}{doi:10.1016/0021-8693(91)90321-X}.

\bibitem[Fuc15]{Fuchs} L.~Fuchs, \emph{Abelian Groups}, Springer Monographs in
Mathematics, Springer, 2015.
\href{https://doi.org/10.1007/978-3-319-19422-6}{doi:10.1007/978-3-319-19422-6}.

\bibitem[HZ00]{HZ} B.~Huisgen-Zimmermann,
\emph{Purity, algebraic compactness, direct sum decompositions, and
representation type}, in \emph{Infinite Length Modules},
H.~Krause and C.~M.~Ringel (eds.), Birkh\"auser, Basel, 2000, pp.~331--367.
\href{https://arxiv.org/abs/1407.2360}{arXiv:1407.2360}.

\bibitem[Kel94]{Keller} B.~Keller, \emph{Deriving DG categories},
Ann. Sci. \'Ecole Norm. Sup. (4) \textbf{27} (1994), 63--102.
\href{https://doi.org/10.24033/asens.1689}{doi:10.24033/asens.1689}.

\bibitem[Kop89]{Kopp} S.~Koppelberg, \emph{Handbook of Boolean Algebras},
vol.~1, J.~D.~Monk with R.~Bonnet (eds.), North-Holland, 1989.

\bibitem[N\"ob68]{Noe} G.~N\"obeling,
\emph{Verallgemeinerung eines Satzes von Herrn E.~Specker},
Invent. Math. \textbf{6} (1968), 41--55.
\href{https://doi.org/10.1007/BF01389832}{doi:10.1007/BF01389832}.

\bibitem[Sch19]{Sch} P.~Scholze, \emph{Lectures on Condensed Mathematics},
joint work with D.~Clausen, University of Bonn, 2019.
\href{https://www.math.uni-bonn.de/people/scholze/Condensed.pdf}{Lecture notes}.

\bibitem[She74]{Sh74} S.~Shelah, \emph{Infinite abelian groups, Whitehead problem
and some constructions}, Israel J. Math. \textbf{18} (1974), 243--256.
\href{https://doi.org/10.1007/BF02757281}{doi:10.1007/BF02757281}.

\bibitem[She75]{Sh75} S.~Shelah, \emph{A compactness theorem for singular
cardinals, free algebras, Whitehead problem and transversals},
Israel J. Math. \textbf{21} (1975), 319--349.
\href{https://doi.org/10.1007/BF02757993}{doi:10.1007/BF02757993}.

\bibitem[She79]{Sh79} S.~Shelah, \emph{On uncountable abelian groups},
Israel J. Math. \textbf{32} (1979), 311--330.
\href{https://doi.org/10.1007/BF02760461}{doi:10.1007/BF02760461}.

\bibitem[ST71]{ST} R.~M.~Solovay and S.~Tennenbaum,
\emph{Iterated Cohen extensions and Souslin's problem},
Ann. of Math. (2) \textbf{94} (1971), 201--245.
\href{https://doi.org/10.2307/1970860}{doi:10.2307/1970860}.

\bibitem[Sta]{Stacks} The Stacks Project Authors, \emph{The Stacks Project},
Tags \href{https://stacks.math.columbia.edu/tag/00OP}{00OP},
\href{https://stacks.math.columbia.edu/tag/065U}{065U},
\href{https://stacks.math.columbia.edu/tag/0ALW}{0ALW} and
\href{https://stacks.math.columbia.edu/tag/079P}{079P}.

\bibitem[UW26]{UW} S.~Unger and J.~Wei,
\emph{Condensed Whitehead Problem}, preprint (2026),
\href{https://arxiv.org/abs/2610.11078}{arXiv:2610.11078}.

\bibitem[Wei94]{Weibel} C.~A.~Weibel, \emph{An Introduction to Homological Algebra},
Cambridge Studies in Advanced Mathematics 38, Cambridge University Press, 1994.

\end{thebibliography}
\endgroup
\end{document}